\documentclass[11pt]{article}
\usepackage[letterpaper,margin=1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,microtype,xcolor,booktabs}
\usepackage{enumitem,needspace,hyperref,bookmark}
\definecolor{inklink}{RGB}{27,72,108}
\hypersetup{colorlinks=true,allcolors=inklink,bookmarksnumbered=true,
  pdftitle={Smaller circuits for permanents and hafnians}}
\setlist{itemsep=2pt,topsep=5pt}
\newtheoremstyle{result}{8pt plus 2pt minus 1pt}{5pt plus 1pt}{\normalfont}{}{\bfseries}{.}{.45em}{}
\theoremstyle{result}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\AddToHook{env/lemma/before}{\Needspace{3\baselineskip}}
\numberwithin{equation}{section}
\hypersetup{bookmarksdepth=2,
  pdfsubject={Arithmetic complexity and polynomial-space evaluation of weighted perfect matchings},
  pdfkeywords={permanent, hafnian, perfect matchings, arithmetic circuits, algebraic branching programs, depth reduction, polynomial space}}
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\title{Smaller circuits for permanents and hafnians}
\author{Contributed by Radu Curticapean, with no claim of authorship}
\date{}
\begin{document}
\begin{center}
{\LARGE \csname @title\endcsname\par}
\smallskip
\csname @author\endcsname
\end{center}

\begin{abstract}
We study weighted perfect matchings on $2n$ vertices. For bipartite graphs we give integer arithmetic circuits and affine algebraic branching programs of size $O(1.8982^n)$ for the permanent. For general graphs the corresponding hafnian bound is $2^{(1-2^{-93})n}$ up to polynomial factors. A common projection enforces disjointness among row blocks and among alternating paths. It yields polynomial-space algorithms over every commutative ring with identity, using $O(1.934386^n)$ operations for the permanent and $2^{(1-2^{-350})n}$ up to polynomial factors for the hafnian. For integer and rational hafnians we obtain a polynomial-space bit bound of $2^{(1-2^{-277})n}$ times a polynomial in the input length. The permanent also has homogeneous depth-four formulas over the integers and inhomogeneous depth-three formulas over the rationals with $O(1.934386^n)$ wires.
\end{abstract}

\section{Introduction}\label{sec:introduction}

A perfect matching has to use each vertex exactly once. How much work
can we share between partial matchings while enforcing this condition?
We study the question for bipartite and general graphs, measuring the
input order in both cases by the number $n$ of edges in a perfect matching.

Write $X$ for an $n$ by $n$ matrix and $A$ for a symmetric matrix on $2n$
vertices. The two weighted sums are
\[
  \operatorname{per}X=\sum_{\sigma\in S_n}\prod_{i=1}^n X_{i,\sigma(i)},
  \qquad
  \operatorname{haf}A=\sum_{M\text{ perfect}}\prod_{uv\in M} A_{uv}.
\]
The diagonal of $A$ plays no role. For the bipartite graph with off-diagonal
blocks $X$ and $X^{\mathsf T}$ and zero diagonal blocks, the two sums agree.
We allow independent edge variables, with no restriction on the support or
rank after specialization.

\begin{theorem}[Circuits and branching programs]\label{thm:circuits}
The permanent has integer arithmetic circuits and affine algebraic
branching programs of size $O(1.8982^n)$. The hafnian has both constructions
over the integers of size $2^{(1-2^{-93})n}\operatorname{poly}(n)$.
\end{theorem}

\begin{theorem}[Polynomial space]\label{thm:space}
Over every commutative ring with identity, deterministic polynomial-space
evaluation takes $O(1.934386^n)$ ring operations for the permanent and
$2^{(1-2^{-350})n}\operatorname{poly}(n)$ for the hafnian. For integer or
rational weights of total bit length $L$, the hafnian can be computed
in polynomial space using $2^{(1-2^{-277})n}\operatorname{poly}(n,L)$ bit
operations.
\end{theorem}

\begin{theorem}[Bounded depth]\label{thm:depth}
The permanent has homogeneous depth-four formulas over the integers with
constant bottom product fan-in and inhomogeneous depth-three formulas
over the rationals. Each family uses $O(1.934386^n)$ wires.
\end{theorem}

The integer identities specialize to every commutative ring with identity.
The circuit constructions may use exponential space. The three
hafnian savings are asymptotic and too small to give a practical speedup.

\subsection{How the constructions fit together}\label{sec:roadmap}

Both algorithms first allow repetitions. We then extract the terms
in which every label occurs exactly once. In the
bipartite case the labels are rows. In the general case they are pairs of
vertices in a fixed reference matching.

\paragraph{Sharing partial computations.}
For the permanent, let a block of rows choose a common column. A signed
sum over partitions cancels every assignment with a collision. Even
within one partition there is a choice of how much to record. For
example, we can represent a triple by selecting a class of columns and
explicitly handling only a pair of rows. A coefficient recovers the
missing information about the third row. Section~\ref{sec:moments}
carries this out simultaneously for all block sizes. The branching
program of Section~\ref{sec:rows} shares the rest of a scan between
partitions that leave the same rows waiting or already covered and the same marker counts.

For the hafnian, superimpose some reference edges on the unknown
matching. Alternating walks through these edges leave a smaller matching
problem. Different subsets of the reference edges give different
matrices, but nearby subsets change the matrix along a few directions
from a common list. Section~\ref{sec:elimination} shares translated
coefficients between all choices with the same initial directions.

\paragraph{Saving space.}
There is a second way to account for a label. If no earlier component
has used it, let it supply a component whose
other labels all come later.
Section~\ref{sec:tools} proves a common projection for this rule. Two
complementary sums over small subsets suffice, and their terms can be
evaluated one at a time. For the permanent this processes one band of
rows at a time. Section~\ref{sec:formulas} also uses the product structure
of the projection to bound depth. For the hafnian we retain one value of
a partial translation and reuse it for many completions. Computing that
value requires precisely the same projection, now on the labels of open
alternating paths. Section~\ref{sec:streaming} gives the split and its
cost. Section~\ref{sec:verification} describes the numerical checks for
both polynomials.

\subsection{Earlier work and versions}\label{sec:prior}

We compare the results with earlier algorithms using the same number
$n$ of pairs. The notation $O^*$ suppresses polynomial factors.
Bj\"orklund \cite[Theorem~1]{hafnian-ryser} gave a polynomial-space
$O^*(2^n)$ hafnian algorithm over commutative rings. See also the
complex hafnian formula of Bj\"orklund, Gupt and Quesada \cite{perm-bgq}.
Li \cite[Corollary~2]{perm-li} used higher derivatives to obtain
$2^{n-\Omega(\sqrt n)}$ time on polynomial-bit integers, including
the bipartite case.

\paragraph{Permanents.}
Bj\"orklund and Williams \cite{perm-bw} give savings over finite rings.
Curticapean \cite[Theorem~1.1]{stars} used the Binet--Minc expansion
\cite[Theorem~2]{perm-minc} to obtain $O^*((2-10^{-40})^n)$ ring
operations and algebraic branching program size over all commutative
rings with identity. Yao, Wang and Liu \cite[Theorem~1]{yao} obtain
$O^*(2^{0.988737n})$ in both models by choosing three size cutoffs with
budgets that together cover every partition.

David Schechter gives a two-table circuit bound of $1.924555044^n$
\cite{tables} and an algebraic branching program bound of $1.924545315^n$
\cite{orders} for sufficiently large $n$. His
\href{https://github.com/dschechter27875/permanent-circuit}{permanent-circuit repository}
includes Lean formalizations for these bounds. His subsequent draft
\cite{covers} proposes division-free branching programs of size
$2^{0.932750000n+o(n)}$ via nested covers. The numerical certificates
for that proposal are separate from the earlier Lean results. We identify
the related row orders, pivot rule and certificate argument below.

\paragraph{General graphs and publication dates.}
On 14 December 2026 Fan and Kang \cite{cycles} used nearby subsets and
low-rank changes of walk matrices for directed Hamiltonian cycles.
On 16 December Radu Curticapean released the permanent and hafnian
bounds of Theorems~\ref{thm:circuits}--\ref{thm:depth}, their proofs
and the verification files in his
\href{https://github.com/counthom/algebraic-complexity}{GitHub repository}
\cite{release}. The present article combines those two manuscripts.
The GitHub release predates the 21 December revision in which Fan and
Kang \cite{matchings} extended their result to perfect matchings.

Both approaches group nearby subsets. Fan and Kang tabulate polynomials
over finite fields. For signed integer weights they obtain a saving of
$1/(10(2^{94}+10))$ per pair in the base-two exponent, with exponential
space, and also treat all matching sizes
\cite[Theorem~1 and Section~5]{matchings}. Here an integral identity
exposes a common set of directions at each center. It lets us work
over arbitrary rings and choose how much of a translation to retain.

\paragraph{Contributions.}
Radu Curticapean directed the investigation. AI systems contributed to the mathematical arguments, exposition, computational checks and review of the proofs. No claim of authorship or priority is made.

\subsection{Models and exact evaluation}\label{sec:arithmetic}

We use the same accounting for the two polynomials. An affine algebraic
branching program (ABP) sums products of affine edge labels over all
source-to-sink paths of a directed acyclic graph. We count edges for ABPs
and binary gates for arithmetic circuits. A linear recurrence in earlier
states gives such a program whenever each transition weight has an ABP.
Insert a separate copy of the weight program on the transition, sharing
the state vertices. Computing the incoming sum at each vertex gives a
circuit. Expanding each affine label costs at most a polynomial factor,
absorbed by the strict margins below. Formulas use unbounded sums and
products with scalars on wires. They also give bounded-depth circuits
of the same wire complexity. At depth three the factors are affine and
terms of different degrees may cancel.

For integer edge weights of absolute value at most $W\ge1$, the absolute
values of the two answers are bounded respectively by
\[
        n!W^n \qquad\text{and}\qquad (2n-1)!!\,W^n .
\]
Evaluate an integral construction modulo a power of two greater than
twice the corresponding bound. The signed representative recovers the
answer with polynomial-bit arithmetic. For rational inputs, clear a
common denominator before evaluation and divide by its $n$th power
afterwards. Thus the constructions of Theorem~\ref{thm:circuits} also
give exact evaluation with the same exponential bounds up to polynomial
factors in $n,L$. The polynomial-space hafnian algorithm for integer
weights will first clear an additional factorial.

\section{Ordering and projecting disjoint components}\label{sec:tools}

Consider a sum of products of component weights. Each component uses a
nonempty set of labels from $[N]=\{1,\ldots,N\}$. In the terms we want,
these sets partition $[N]$. The following two examples explain which
components will matter.
\begin{center}
\begin{tabular}{@{}lll@{}}
\toprule
 & Permanent & Hafnian \\
\midrule
Label & Row & Reference pair \\
Component & Rows choosing a column & Alternating path or cycle \\
Eligible for an anchor & Bounded block & Short open path \\
Information used for the cost & Block sizes & Number of paths \\
\bottomrule
\end{tabular}
\end{center}

Give each label one of $K$ ordered colors. If an eligible component has a
unique label of minimum color, call that label its \emph{anchor}. We can
omit the visit to the anchor while recording all the other visits. The
omitted visit will be forced when its color is processed. This saves work
if many components have anchors. We first find enough good colorings,
then explain how to use them without counting a term twice.

\subsection{One list of colorings}\label{sec:orders}

A single list of colorings will serve all the candidate partitions. We only need
information about disjoint sets of bounded size. This also covers
matchings with arbitrarily long paths, since we can test the short paths
alone.

\begin{lemma}[Simultaneous counts]\label{lem:orders}
Fix positive integers $B,K$ and a tolerance $\epsilon>0$. For every
sufficiently large $N$ we can construct in deterministic polynomial time
a list of $O(\log(N+2))$ colorings $[N]\to[K]$ with the following
property. Take any family of disjoint ordered tuples of distinct labels,
each of length between $1$ and $B$. Some coloring on the list simultaneously
gives, for every length $s$ and color pattern $\gamma\in[K]^s$, a count
within $\epsilon N$ of $m_s/K^s$, where $m_s$ is the number of tuples
of length $s$. In every coloring, the number of labels in each initial
segment of colors differs from its uniform expectation by at most
$\epsilon N$.
\end{lemma}

\begin{proof}
Choose a small constant $\delta>0$. On every ordered tuple of at most
$2B$ distinct labels require the frequency of each color pattern
\emph{across the list} to be within $\delta$ of its uniform probability.
There are polynomially many tests. A list of $\lceil c\log(N+2)\rceil$ independent
uniform colorings passes all tests with positive probability
for sufficiently large fixed $c$. Indeed each frequency test has a
binomial tail exponentially small in the list length. Each of the
additional initial-segment tests has a binomial tail exponentially small
in $N$.

For a deterministic construction, fix the colors one at a time, keeping
the sum of conditional failure probabilities below one. For a tuple
test the occurrences in the different colorings are independent
conditional on the fixed entries. Each occurrence has probability zero
or $K^{-r}$, where $r$ positions remain free. Multiplying their linear
probability generating functions gives the tail exactly. For a segment
test the free entries in its coloring are still independent. This takes
polynomial time with rational arithmetic, taking rational tolerances
slightly smaller if necessary.

Now fix the family in the statement and choose a uniformly random
member of this deterministic list. For a given pattern let $I_D$
indicate its occurrence on a tuple $D$ of the specified length and put
$p=K^{-s}$. The joint test on two different tuples gives
\[
  \big|\mathbb E (I_D-p)(I_E-p)\big|\le 3\delta
  \qquad(D\ne E).
\]
Consequently the mean square deviation of their count from $m_sp$ is at
most $N+3\delta N^2$. There are only $\sum_{s=1}^B K^s$ patterns.
Markov's inequality and a union bound give the assertion by first taking
$\delta$ small and then $N$ large.
\end{proof}

Order a set by its labels when applying the lemma. For a fixed finite list of weighted sums of the counts, choose
$\epsilon$ small enough to approximate every sum to the desired
accuracy times $N$. For a concrete term, use the
\emph{first} coloring meeting the chosen tests. Schechter
\cite[pp.~5--6]{orders} uses a related first acceptable order for
permanent computations. Here, when adding a component, we update the
counts for the current coloring and all earlier ones. At the end the
current one must pass and every earlier one must fail. A constant number
of counts per coloring costs $\exp(O(\log^2(N+2)))$ states. We can
equally record the counts by marker exponents. The tests then apply to
individual expanded terms before weights with different counts are
combined. This works for signed weights as well.

\subsection{A projection using two Boolean sums}\label{sec:project}

Give label $i$ a visit variable $t_i$. For a chosen coloring, put the
weight of each anchored component, multiplied by all its visits except
the anchor, in the sum $a_i$ at its anchor $i$. Thus $a_i$ uses only
visits of strictly later colors. All other components retain every
visit. Form their residual product by taking, for each label $j$, one
plus the sum of those components whose least numerical label is $j$,
and multiplying the resulting factors. Components with the same least
label could never both occur in a partition. Extra terms with repeated
visits may be included in this product since they will disappear.

Process colors in increasing order. For the current class $U$ of
size $u$, let $F$ denote the polynomial left by the preceding steps.
Write $t_S=\prod_{i\in S}t_i$, and let $[t_S]_U$ require exponent zero
at all other labels of $U$. For $0\le d\le u$, apply
\begin{equation}\label{eq:project}
    \mathcal P_{U,d} F
       =\sum_{\substack{S\subseteq U\\ |S|=d}}
          [t_S]_U F\prod_{i\in U\setminus S}a_i .
\end{equation}
For instance, on $U=\{1,2,3\}$ and $d=2$, the polynomial
$c\,t_1^2+b\,t_1t_2+e\,t_2t_3$ gives $b\,a_3+e\,a_1$.
The repeated visit disappears and each surviving term acquires the
weight at its unused label.

Indeed, labels in $S$ have already been visited exactly once. Every
other label in $U$ must be the anchor of one component, as later
anchors cannot reach it. Conversely each partition prescribes its set
$S$ at each step. Summing over the resulting degree lists counts it once
in the chosen coloring. There are polynomially many lists since $K$ is
fixed. Restrictions on the numbers of anchors can be imposed before
evaluating a list, using $u-d$ for their number in $U$.

\begin{lemma}[Complementary subsets]\label{lem:subsets}
Over any commutative ring with identity, \eqref{eq:project} uses at most
\begin{equation}\label{eq:eval}
      2\sum_{j=0}^{\lfloor d/2\rfloor}\binom uj
             \ \le\ 2(1+y^2)^u y^{-d}\qquad(0<y\le1)
\end{equation}
evaluations of $F$ in truncated polynomial rings of polynomial rank
over the coefficient ring. Each evaluation substitutes a scalar
multiple of a Boolean value for each current visit, with the scalar
allowed to depend on the label and later visits.
\end{lemma}

\begin{proof}
First suppose the complementary weights $a_i$ are all one. Take the
part $F_d$ homogeneous of degree $d$ in the current visits by inserting
a common variable $z$ and extracting $[z^d]$. Form the two expressions
\[
 \begin{aligned}
 P(x)&=(1+x)^{d-u}\sum_{J\subseteq U}x^{|J|}
                         F_d(\mathbf 1_{U\setminus J}),\\
 Q(x)&=(1+x)^{d-u}\sum_{J\subseteq U}x^{|J|}
                         F_d(\mathbf 1_J).
 \end{aligned}
\]
A monomial of support size $r$ contributes its coefficient times
$(1+x)^{d-r}$ to $P$ and $x^r(1+x)^{d-r}$ to $Q$.
Thus both are polynomials of degree at most $d$ and
$Q(x)=x^d P(1/x)$. Their coefficients through $\lfloor d/2\rfloor$
suffice to reconstruct $P$, using the middle coefficient only once.
Those coefficients require only the indicated small subsets since the
normalizing factor has a power series at zero. At $x=-1$ exactly the
monomials with $r=d$ survive.

For general weights put $L_i=1+w(a_i-1)$ and work modulo $w^{u+1}$.
Apply the unweighted calculation to
\begin{equation}\label{eq:deform}
       \left(\prod_{i\in U}L_i\right)
       F\big(t_i/L_i\text{ for }i\in U\big).
\end{equation}
Each $L_i$ is a unit, including when $a_i=0$. On a surviving monomial
only $\prod_{i\in U\setminus S}L_i$ remains. Its degree in $w$ is at
most $u$, so summing the retained coefficients gives the required
weight. Finally $y^{2j}\ge y^d$ on the range in \eqref{eq:eval}, which
gives the bound by the binomial theorem.
\end{proof}

\subsection{Local costs and a global entropy bound}\label{sec:cost}

We use Lemma~\ref{lem:subsets} in two ways, depending on how much
we know about the degree list. Let $u_j,d_j$
denote the class sizes and residual degrees. Ignoring the constant
factor $2^K$, the logarithm of the evaluation count is bounded by
\begin{equation}\label{eq:local}
     \sum_{j=1}^K
       \big(u_j\log(1+y_j^2)+d_j\log(1/y_j)\big)
                   \qquad(0<y_j\le1).
\end{equation}
For the permanent we can estimate each $d_j$ separately from the
band patterns of the blocks, as we show in Section~\ref{sec:rowproject}.
We can then choose $y_j$ separately for each class.

For the hafnian we will know only a lower bound $a$ on the total
number of anchors. Then $\sum_j d_j\le N-a$. Take the same $y$ in
every class and set $p=(N-a)/(2N)$. Using $y^2=p/(1-p)$ in
\eqref{eq:eval} gives a total of at most
\begin{equation}\label{eq:entropy}
        2^K\,2^{N H_2(p)},\qquad
        H_2(p)=-p\log_2 p-(1-p)\log_2(1-p).
\end{equation}
We use $0\le a\le N$ and take the limiting value at $p=0$. This
estimate does not require the anchors to be evenly distributed.

\subsection{Streaming the markers over arbitrary rings}\label{sec:grid}

We now account for space. Suppose the residual product and the anchor
sums admit polynomial-time scalar evaluation, as they do below.
For each degree list evaluate the nested substitutions on demand.
At a leaf compute the values of the last color first, so that earlier
anchor sums see the assigned later values. The variables for homogeneous
degree and for the truncated units contribute only a constant number
of axes of degree $O(N)$. Their combined rank is polynomial. The two
Boolean sums can also be accumulated one term at a time.

The remaining markers need a different argument because their number
may grow. Suppose that the projected polynomial has degree at most $D$
in each of $r$ markers. For each accepted exponent vector, stream the
product of the univariate Lagrange coefficient weights against values
on a product grid of $D+1$ points per axis. This costs at most
$(D+1)^{2r}$ times a polynomial and uses polynomial space when $D,r$
and the cost of the acceptance test are polynomially bounded. In
particular, the overhead is $\exp(o(N))$ for polynomial $D$ and
$r=O(\sqrt N+\log(N+2))$. For the $O(\log(N+2))$ counts of earlier
orders alone it is $\exp(O(\log^2(N+2)))$.

\begin{lemma}[Interpolation grid]\label{lem:grid}
For any commutative ring $R$ with identity there is an $R$-algebra,
free of polynomial rank in $D+1$ as an $R$-module, with $D+1$ points
whose pairwise differences are units. One algebra serves all the axes.
\end{lemma}
\begin{proof}
Take distinct primes $P,Q>D$ of size $O(D+1)$ and adjoin $x$ modulo
the monic cyclotomic polynomial $\Phi_{PQ}(x)$. Use $1,x,\ldots,x^D$.
The element $x$ is a unit. For $1\le j\le D$ we have
$\Phi_{PQ}(x^j)=0$ since raising a primitive $PQ$-th root to the $j$th
power preserves its order. This divisibility holds over the integers
and hence after base change. Also $\Phi_{PQ}(1)=1$. Subtraction gives
an explicit inverse of $1-x^j$. The quotient is free in the power
basis, and taking its constant coordinate recovers any answer in $R$.
\end{proof}

This polynomial rank suffices for evaluation. For the shallow
formulas in Section~\ref{sec:formulas} we will use a logarithmic rank
to control the number of terms in the expansion.

\section{Recovering row partitions for the permanent}\label{sec:moments}

The labels in Section~\ref{sec:tools} will first be the $n$ rows of $X$.
We need to sum over partitions whose blocks can be arbitrarily large.
The purpose of this section is to reduce that sum to equations in which
every block handled explicitly has bounded size. We pay for the remaining
rows by assigning classes to columns. The reduction has integer
coefficients, so the same equations will serve all three theorems.

\subsection{Which blocks to keep explicit}

We first group partitions by their lists of block sizes. This lets us
choose a different representation for each list while retaining an
order in which the answers can be recovered.

For a histogram \(b\) with \(\sum_s sb_s=n\), let \(A_b\) sum over unordered row partitions having \(b_s\) blocks of size \(s\), with the following product weight. Each block \(D\) of the row partition contributes \(\sum_j\prod_{a\in D}X_{aj}\). Different blocks choose columns independently. In particular
\[
 \operatorname{per}X=\sum_b(-1)^{n-\sum b_s}
             \left(\prod_{s\ge1}((s-1)!)^{b_s}\right)A_b.
\]
This is the Binet--Minc expansion \cite{perm-minc,stars}. Fix an assignment of rows to columns and partition each fiber into cycles of a permutation. A block of size \(s\) gives \((s-1)!\) cyclic orders and sign \((-1)^{s-1}\). The sum of signs on a fiber vanishes if its size exceeds one. With two rows the formula subtracts \(\sum_j X_{1j}X_{2j}\) from the product of the two row sums.

We recover the \(A_b\) in an order that permits subtraction of earlier answers. Fix a constant \(B\). Order the histograms by increasing total number of blocks and then by decreasing lexicographic order of \((b_n,\ldots,b_1)\).

For sizes above \(B\), make an exterior class for each adjacent pair \(l,l+1\), starting at \(l=B+1\) and increasing by two. Prescribe position count \(b_l+b_{l+1}\) and row count \(lb_l+(l+1)b_{l+1}\). Omit empty classes. There are \(O(\sqrt n)\) nonempty classes since their least sizes are distinct. Hence their marker lists, like all histograms of mass at most \(n\), have at most \(\exp(O(\sqrt n\log(n+1)))\) possibilities.

For a fixed target \(b\) take any fixed number \(R\) of ordinary assignment classes, besides the inactive class and the exterior classes for consecutive pairs of sizes above \(B\). At each size \(j\le B\) choose nonnegative integers
\begin{equation}
                     h_j+\sum_{i=1}^R m_{ji}=j .
\label{eq:budget}
\end{equation}
There is a separate allowance for each of the \(b_j\) blocks. One allowance pays for one of the following options.

\begin{itemize}

\item
  A free explicit block of size \(1\le s\le h_j\), whose column can be chosen freely.
\item
  A position in class \(i\) with \(m_{ji}\ge1\). With the same position in the accounting one may also pay for one explicit block of size \(2\le s<m_{ji}\), whose column is restricted to that class.
\end{itemize}

The term \emph{free} describes the choice of column. It still costs the price of an explicit block. In the actual sum, several restricted blocks may use the same column. Neither a matching in the accounting nor an order of those blocks is enumerated. Exterior positions have their prescribed counts and sums and no restricted blocks.

Write \(B_s\) for the charge of a whole explicit block with \(B_0=B_1=0\) and the other charges nonnegative and nondecreasing. Write \(g_i\ge0\) for the class charges. Section~\ref{sec:prices} will account separately for costs that
are independent of the block counts. A desired block of size \(j\) is charged the largest entry selected from the following lists, taking the indicated prefix lengths.
\begin{equation}
 \begin{array}{c|l|c}
  &\text{list}&\text{length}\\ \hline
  \text{free}&B_1,B_2,\ldots & h_j\\
  \text{class }i& g_i+B_0,\ g_i+B_1,\ g_i+B_2,\ g_i+B_3,\ldots &m_{ji}
 \end{array}
\label{eq:prices}
\end{equation}
If the prices are fixed, take entry \(j\) of the sorted merge, breaking ties in prefix order. When there are several phases, \eqref{eq:budget} must be the same at all phases. Fix these choices once for each histogram. The equations for each
choice share the enumeration of column assignments.

For example, one class with its first three entries costs \(g_1+B_2\) at the last entry. Once a set of columns has been selected, the pair of rows \(a,b\) can take the explicit weight \(\sum_{c\text{ in class }1} X_{ac}X_{bc}\). This works at the price of an ordinary pair. Writing $Z_1$ for the marker of a single row in this class, the
interpolation gets an extra column \(\binom{s}{2}Z_1^{s-2}\) for moment index \(s\).

\subsection{Choices at a column}

We encode all allowed ways of filling a single column. Cancellation at empty columns will let us charge just the active columns we enumerate.

Let \(W_s\) mark a free explicit block of size \(s\le B\). For each ordinary class \(i\) use \(U_i\) for a position, \(Z_i\) for a single row and \(V_{ik}\) for an explicit block of size \(k\ge2\) in that class. Only \(k\le B\) are needed. For the exterior classes use the same notation \(U_i,Z_i\) but no \(V\). Put \(W_s=0\) for \(s>B\). In the following exponential generating functions \(t\) records a set of named rows at one column. They are a convenient way to prove identities with integer coefficients. For every \(i\) put
\[
 \begin{aligned}
 M_{is}&=\sum_{\pi\vdash[s]}\prod_{D\in\pi}v_{i,|D|},
      &v_{i1}&=Z_i,\qquad v_{ik}=V_{ik}\quad (k\ge2),\\
 M_i(t)&=\sum_{s\ge0}M_{is}t^s/s!
       =\exp\left(Z_i t+\sum_{k\ge2}V_{ik}t^k/k!\right).
 \end{aligned}
\]
The unused markers are zero. Here \(\pi\) runs over set partitions and \(M_{i0}=1\).

Choose one class at each column. Give class \(i\) weight \(U_i\) and give inactivity weight \(1-\sum_i U_i\). For a fixed assignment sum over partitions of all rows into free explicit blocks, class-restricted explicit blocks and singleton events carrying the appropriate \(Z_i\). At an inactive column there can only be free blocks. Summing over the choices at one column gives the factor
\begin{equation}
     \exp\left(\sum_{s\ge1}W_s t^s/s!\right)
                 \left(1+\sum_i U_i(M_i(t)-1)\right).
\label{eq:column}
\end{equation}
In particular empty activated positions cancel.

To extract a coefficient with prescribed \(U\) exponents one need only enumerate actual active sets with counts at most those exponents. The inactive power on the other positions is handled by scalar multiplication. Every restricted block uses just the actual class at the chosen label. The accounting bound therefore applies even to terms later canceled by the inactive scalar. The charges \(g_i\) must be nonnegative for this argument. For an exterior class the cost is bounded in the same way by its full prescribed count. An individual row not used by an explicit block gives one linear form, summing over the active columns. All marker degrees and counts, including those of the exterior classes, use \(\exp(o(n))\) possibilities. No tests involve the values of the matrix variables.

\subsection{Triangular equations}

The column weights give equations in the unknown partition sums. We first separate histograms by their number of blocks and then isolate the large blocks.

For \(s\ge1\) put \(Y_s=\sum_i U_i M_{is}\), including the exterior classes for now. Taking the formal logarithm in \eqref{eq:column} gives the integer cumulants
\begin{equation}
   K_s=W_s+\sum_{\pi\vdash[s]}(-1)^{|\pi|-1}(|\pi|-1)!
                               \prod_{D\in\pi} Y_{|D|}.
\label{eq:cumulants}
\end{equation}
Thus the actual equations give coefficients of \(\sum_c A_c\prod_s K_s^{c_s}\), by partitioning the rows within each column. In \eqref{eq:cumulants} every term has degree at least one in \((W,U)\), with degree-one part \(W_s+Y_s\). At total degree \(T=\sum b_s\) the terms with fewer than \(T\) blocks are already known, and those with more cannot occur. Also remove the known terms with the same count and a lexicographically larger list. Each removal uses only scalar coefficients of \eqref{eq:cumulants}.

Take prescribed counts and sums on each exterior class for its pair of consecutive sizes starting at \(B+1,B+3,\ldots\). At equal block count an exterior position takes one whole block of some size. At fixed count and sum, balancing those sizes to the prescribed adjacent pair minimizes every convex function summed over the positions. Apply this to the functions \(s\mapsto(s-a)_+=\max(s-a,0)\). For every integer \(a\ge B\) the total \(\sum_s(s-a)_+c_s\) cannot decrease. On ordinary positions the contributions to each hinge are nonnegative, regardless of the internal splits in \(M_{is}\). A change above the cutoff would have first difference positive in descending lexicographic order. Equality at the hinges forces the exterior pairs individually and excludes other uses above \(B\). The exterior contributes coefficient one.

More explicitly, after fixing the exterior exponents, replace each remaining factor $W_s+Y_s$ by a variable $L_s$. We are left with an ordinary polynomial \(P_B(L_1,\ldots,L_B)\), with \(A_b\) the desired leading coefficient and no lexicographically larger exponent list. In the rest of the proof \(Y\) uses just the \(R\) ordinary classes. The available coefficients concern
\[
                            P_B(W+Y).
\]
We now show that the coefficients satisfying \eqref{eq:budget} suffice. The argument works for every polynomial with this leading degree condition.

\subsection{Changing one moment by formal substitution}

We extract the target coefficient from the largest remaining index downwards. The key is to move just that moment, even though several moments use the same markers.

At step \(j\) in descending order put \(P_{j-1}=[L_j^{b_j}]P_j\). Write \(h=h_j\) and \(m_i=m_{ji}\). Temporarily vary the following \(j-h\) coordinates, using an auxiliary parameter \(u\).
For each class \(i\) with \(m_i>0\) vary \(U_i\) and the coordinates \(v_{ik}\) for \(1\le k<m_i\). For the increments use
\[
 E_{i0}=U'_i-U_i,\qquad E_{ik}=U_i(v'_{ik}-v_{ik})\quad(1\le k<m_i).
\]
With zero constant increments solve
\begin{equation}
                  Y'_s=Y_s+\mathbf{1}_{s=j}u,\qquad h<s\le j .
\label{eq:shift}
\end{equation}
For \(1\le s\le h\) put \(W'_s=W_s+Y_s-Y'_s+\mathbf{1}_{s=j}u\). This includes the all-free case \(h=j\). All other \(W\) are unchanged. The effect on the first \(j\) moments is just to add \(u\) at the last one. Substituting and taking \([u^{b_j}]\) therefore gives \(P_{j-1}(W+Y)\) because the degree in \(L_j\) was at most \(b_j\).

\paragraph{The linear inverse.}

We solve \eqref{eq:shift} formally. A confluent Vandermonde determinant will let us clear denominators with a leading coefficient equal to a sign.

At \(V=0\) the linear matrix for \eqref{eq:shift} has columns
\[
                       \binom{s}{k}Z_i^{s-k},\qquad 0\le k<m_i,
\]
where the entry is zero if \(k>s\). This follows by choosing the \(k\) rows of a single marked block, or differentiating the singleton variable at \(k=1\). At \(k=0\) it is the column for the position weight. Its determinant, up to sign, is
\[
             \prod_i Z_i^{(h+1)m_i}\prod_{i<i'}(Z_{i'}-Z_i)^{m_i m_{i'}} .
\]
For exponents starting at zero, expand the ordinary Vandermonde with the \(m_i\) points \(Z_i+a_{ik}\) at each class. The coefficient taking distinct powers \(0,\ldots,m_i-1\) of the increments in their given order comes from the within-class Vandermonde alone, times the constant cross-class differences. The determinant expansion on the other side gives these Hasse columns. Multiplication by \(z^{h+1}\) changes the columns by a triangular Hasse product rule with diagonal \(Z_i^{h+1}\).

Consequently the full linear matrix is invertible over formal series in the \(V\)'s with coefficients in
\[
       \mathbb Z[Z_i^{\pm1},(Z_i-Z_{i'})^{-1}:i\ne i'] .
\]
We also allow Laurent monomials in the \(U\)'s. Solve \eqref{eq:shift} one order at a time with the same linear inverse. This step requires no numerical division. When composing these operations one can always use expansions first in the new parameter \(u\), then in the variables \(V\). At fixed \(u\) order \(d\), the substitutions lower the total \(V\) degree by at most \(d\). Thus every requested coefficient is a finite sum.

\subsection{Why the chosen blocks suffice}

Every coefficient used by these substitutions must fit the allowances in \eqref{eq:prices}. We track the loss of class positions as the auxiliary parameter gains degree.

At order \(d\ge1\) the terms of each \(E_{ik}\) are \(U^{-\alpha}\) times series independent of \(U\), where \(\alpha\) is coordinatewise nonnegative, supported on the varied classes and \(|\alpha|=d-1\). Indeed the linear solve uses no \(U\). A term of degree \(k\) in the increments of \(U_iM_{is}\) has factor \(U_i^{1-k}\). In a product of \(k\) increments of total order \(d\) the inductive inverse degree is \(d-k\). This proves the assertion and gives the same conclusion for \(Y'_s-Y_s\) at every \(s\).

Follow a contributing term of the substitutions on an input monomial, counting decreases in the exponents of \(W,U,V\). A positive-order change has the following costs.

\begin{itemize}

\item
  Removing \(W_s\) uses one free allowance at \(s\le h\). At order \(d\) the change also removes \(d-1\) units of \(U\) from varied classes.
\item
  A change to \(U_i\), relative to its original power, or to \(Z_i\), at order \(d\) removes \(d\) units of \(U\). For a change to \(Z_i\) this includes the factor \(U_i^{-1}\). This reasoning also applies to a negative exponent or the expansion of an inverse difference.
\item
  Removing a factor \(V_{ik}\) at order \(d\) requires \(2\le k<m_i\) and removes a unit of that same \(U_i\) through \(E_{ik}/U_i\). It removes another \(d-1\) units of \(U\) from varied classes.
\end{itemize}

Coefficients of the changes can also create positive powers of \(V\). They cannot create \(U\) or \(W\). Take the final coefficient with \(W,V\) exponents zero and each \(U_i\) exponent zero. Every original \(V\) must have been removed somewhere. Keep its assigned class unit there, and ignore the extra \(V\)'s created and later removed, counting their class units as bare positions. The order \(b_j\) has spent exactly \(b_j\) allowances. This proves the rule simultaneously for all phases and all nonnegative prices in \eqref{eq:prices}. In particular the calculation does not assume at most one restricted block at a given column in \eqref{eq:column}.

\subsection{Recovering the integer coefficients in polynomial space}

We now remove the formal inverses. The same calculation controls the size of the integers used by the algorithm.

The result of the full extraction is \(A_b\). Clear a common denominator of powers of the \(Z_i\) and their differences and read the coefficient at its leading monomial. The corresponding denominator coefficient is a sign. This gives an integral linear combination of the allowed equations. It works after specialization to every unital commutative ring.

For a coefficient computation the sum of orders of all the changes is at most \(n\). After each change in descending order one can discard total \(V\) degrees larger than the remaining sum of orders. For the linear inverse truncate by the geometric series about its value at \(V=0\). Through \(V\) degree \(n\) this uses at most \(n\) positive-degree matrix factors. Each entry of this truncated inverse has a denominator dividing a polynomial power of the displayed determinant, by the adjugate formula. For an order-\(d\) coefficient, iterating the nonlinear substitution gives trees with at most \(d\) leaves. There are still only \(O(n)\) vertices per tree since the nonlinearity has no unary terms after the linear part is moved to the left. With a fixed number of variables and fixed \(B\), the common denominator exponents, numerator degrees and bit lengths remain polynomial. These calculations are for scalars. No inverse involving a matrix entry occurs.

\paragraph{Computing the triangular inverse.}

We need to undo the earlier subtractions without storing the full triangular matrix. The lexicographic argument gives polynomial chain length if \(B\) is fixed. If different strategies use different fixed cutoffs, write \(B\) for their maximum in the following potential. Here exterior sizes are those strictly above that maximum. Changes between a smaller cutoff and \(B\) are included in the bounded lexicographic list. The hinge inequalities hold at all thresholds above each cutoff. At fixed block count, on any error from \eqref{eq:cumulants} with a different exterior histogram, the sum
\[
                     \sum_s (s-B)_+^2 c_s
\]
strictly increases over the corresponding sum at \(b\). Indeed the square on the nonnegative integers is a positive linear combination of all the relevant hinges, with coefficients \(1,2,2,\ldots\) starting at \(B\). Each hinge is nondecreasing. At equality the exterior is fixed and only the lexicographic list at sizes at most \(B\) can change. There are at most \((n+1)^B\) such lists. The square sum is at most \(n^2\), and the block count can decrease only \(n\) times. Using the integral linear extraction at one target, all errors on already subtracted entries come from coefficients of those same assignment rows. Thus this chain bound applies to the actual linear equations, independently of the separate use of a lexicographic leading term to prove the extraction.

Scalar entries of the triangular system can be generated without enumerating set partitions. In \eqref{eq:cumulants} group partitions by their size counts \(a_s\), with multiplicity \(r!/\prod_s((s!)^{a_s}a_s!)\) on \(r\) named rows. Multiply the resulting polynomials with the requested marker caps, discarding larger exponents. The total number of marker indices is \(\exp(O(\sqrt n\log(n+1)))\). For polynomial space, compute each product coefficient recursively by halving the factor list and summing all splits of its index. The depth is logarithmic and the time is \(\exp(o(n))\). The fixed-dimensional series calculations above use polynomial space directly. The same halving recursion evaluates each power of the strictly triangular error matrix up to the chain bound, summing over the same number of histograms at each level. All scalar bit lengths stay polynomial, since along a chain only polynomially many polynomial-bit factors are multiplied and the logarithm of the number of paths is polynomial. Thus we may stream the integer linear combination for
Theorem~\ref{thm:space} or put it in the outer sum of the ABP or formula.

\section{Two evaluations of the permanent}\label{sec:rows}

Fix a column assignment and the counts in one equation. Each row participates in one bounded explicit block or one singleton event. Sum the eligible column weights independently at each block, marking its kind. A singleton event at row \(a\) contributes the linear form \(\sum_{c\text{ active}}X_{ac} Z_{i(c)}\) where \(i(c)\) is the class of column \(c\). Both evaluations use the orders of Lemma~\ref{lem:orders}. One stores a set of
rows at each cut. The other evaluates the projection \eqref{eq:project}
for each band. Logarithms in this section are natural.

Divide the unit interval into $K$ equal bands of width $\Delta=1/K$.
Apply Lemma~\ref{lem:orders} to the explicit blocks and singleton events,
ordering rows of the same color by index. For a fixed row partition,
test the counts of all band patterns for each block size. A sufficiently
small fixed tolerance controls any fixed list of linear combinations of
these counts at every band boundary. Taking the prefix tolerance below $\Delta/2$ bounds the size of
each band by $2\Delta n$, by differencing consecutive prefixes. Use the first successful
coloring as in Section~\ref{sec:orders}, independently of the values of
the entries of $X$.

\subsection{A scan with waiting rows}\label{sec:scan}

The branching program stores only rows whose status differs from the default at a cut. We use the weighted pivot rule also given by Schechter \cite[p.~3]{covers}, with prices \(A,C\) for the two kinds of rows.

Choose positive numbers \(A,C\). For a block of size \(s\) use pivot rank \(\lceil sC/(A+C)\rceil\). Scan the ordered rows. A covered row is skipped. At an uncovered row we may skip it for later, take a singleton event, or choose an explicit block of uncovered rows with this pivot. Choose its earlier members among the waiting rows and its later members among the uncovered future rows. Enumerate these members in increasing order and mark the block covered. Enforce all counts, ownership and complete coverage at the end. Every partition determines exactly one such scan for its owning order. The pivot forces the block choice, and every preceding member must have waited.

At a cut store the missed rows in the past and the covered rows in the future. If a block has \(h\) rows in the past, it contributes exactly \(\min(Ah,C(s-h))\) to their weighted size at prices \(A,C\). Before the pivot the first argument of the minimum is smaller, and from the pivot on the second is no larger. For instance, if \(A=C=1\) a triple is selected at its middle row and contributes \(0,1,1,0\) as the cut passes its members. Singleton events cost zero. At a band boundary \(p\) cap that size by its independent mean plus
the chosen slack. The number of members of each block in the past
has distribution $\operatorname{Bin}(s,p)$ under independent colors.
The pattern test above therefore guarantees the required cap. Inside a band allow an extra \(O(B\max(A,C))\) times the band width in rows, since only blocks meeting the band can change. One may impose these caps by rational upper approximations with arbitrarily small extra slack. The owning order survives. For \(l\) past rows the number of masks of weighted size at most \(w\) is bounded by
\[
 e^w(1+e^{-A})^l(1+e^{-C})^{n-l}
\]
by summing exponential weights. Masks can be generated by extending feasible prefixes. Counts and order tests multiply the bound by \(\exp(O(\log^2(n+2)))\). Transitions expand into polynomially many paths of affine edges because the explicit sizes are bounded. This proves the claimed mask cost including paths that never reach acceptance.

\subsection{Processing a band without a table}\label{sec:rowproject}

We now use the same orders in the projection algorithm. If a block has
a unique earliest row by band, put its weight, markers and all other
visits in the anchor sum $a_i$ of that row. This includes every singleton
event. Blocks tied in their earliest band go into the residual product
of Section~\ref{sec:project}. At most $n$ factors occur, each of degree
at most $2B$ in visits and matrix entries together. The same degree
bound holds for the $a_i$. These bounds on individual factors are the
additional information that will make depth reduction possible.

Enumerate degree lists in \eqref{eq:project} consistent with the band
counts and the tolerance tests, and enforce the marker conditions after
projection. For a block of size $s$ the expected number of anchors in
a band with right endpoint $p$ is $s\Delta(1-p)^{s-1}$. Its expected
contribution to the residual degree in that band is consequently
\[
             s\Delta\big(1-(1-p)^{s-1}\big).
\]
Use \eqref{eq:local} with one value of $y$ in each band. Refining the
bands within intervals of constant $y$ gives the integrals in
Section~\ref{sec:projectionprice}. Fix the grid first, then the
tolerances, so discretization and counting errors are arbitrarily small
multiples of $n$. The projected polynomial has polynomial degree in each
of $O(\sqrt n+\log(n+2))$ markers. The interpolation argument of
Section~\ref{sec:grid} gives subexponential overhead in polynomial space. Finitely many small orders can be handled directly.

\subsection{Charging assignments and rows together}\label{sec:prices}

We combine the number of class assignments with the cost of processing the rows. The resulting bounds are linear in the fractions of rows in each block size. Choose a fixed size limit \(B\). Write \(x_j=j b_j/n\) for \(j\le B\) and \(x_{B+1}=1-\sum_{j\le B}x_j\). Select the lists of Section~\ref{sec:moments} for the desired \(b\). For position prices \(g_i\) and explicit charges \(B_s\), write \(L_j\) for the largest of the \(j\) selected entries. These charges are for a whole block. The log cost divided by \(n\), with arbitrary fixed slack, is at most
\begin{equation}
 F+\log\left(1+\sum_{i=1}^R e^{-g_i}
                +\frac{e^{-(B+1)\lambda}}{1-e^{-2\lambda}}\right)
   + \sum_{j=1}^B\frac{x_j}{j}L_j + x_{B+1}\lambda .
\label{eq:profile}
\end{equation}
The exterior class prices are \((B+1)\lambda,(B+3)\lambda,\ldots\) on adjacent exterior pairs, \(\lambda>0\). The multinomial estimate for the actual activation counts uses the indicated sum of exponentials. Its positional cost is bounded by the cost of the prescribed counts since all prices are nonnegative. At any fixed assignment each restricted block has a choice of labels contained in the full column set. It uses a marker for its class but no change in visits, mask, calibration, or row limit. The row charges therefore apply to the combined multiplicities of free and restricted explicit blocks. At a fixed assignment a remaining row gives one singleton event. The allowance proof covers all the equations needed to recover an answer including the ones with different actual explicit counts. The overhead for coefficients and inversion is subexponential.

Indeed, give each class weight \(e^{-g_i}\), the inactive symbol weight one and the exterior symbols weights \(e^{-l\lambda}\). Summing word weights gives the indicated parenthesis to power \(n\) as an upper bound. Multiply by the exponential of the allowed total position price to bound the number of assignments. Here \(F\) denotes the row cost independent of the block counts.

\subsection{One strategy for all cuts of the scan}\label{sec:abpprice}

A single choice of coordinates must control every cut of the same scan. We therefore fix the coordinate order before bounding the cost at different cuts.

Use \(B=110\). For positive \(A,C\) take the pivot rule of Section~\ref{sec:scan}. The two charges at a cut $p$ are
\[
 \begin{aligned}
 F(p)&=p\log(1+e^{-A})+(1-p)\log(1+e^{-C}),\\
 B_s(p)&=\mathbb E\min(AH,C(s-H)),\qquad H\sim\operatorname{Bin}(s,p).
 \end{aligned}
\]
In the lists for \(j\) in \eqref{eq:prices} use the first \(j\) letters of a word of length \(B\). A zero takes the next free coordinate starting at \(1\). A positive letter \(i\) takes the next coordinate of class \(i\) starting at \(0\). The same word is used at every phase. This gives a valid choice of prefixes. The corresponding price \(L_j(p)\) is a running maximum. Each whole-block price is concave in \(p\), so replace each by a tangent at the midpoint of the cell and take both endpoint maxima. The maximum of affine functions is convex. Interpolating its endpoint values gives a majorant throughout the cell.

Here \(F\) pays for the two masks and \(B_s\) measures the expected contribution of one block. Adding an independent slot cannot decrease the minimum. The function of \(H\) is discretely concave, so \(B_s(p)\) is concave in \(p\) by the second derivative of its Bernstein representation.

A separate limiting choice has no ordinary classes and all sizes through \(B\) explicit. Use the row charge at those sizes and replace the tail price by \(\min(Ap,C(1-p))\) since the expectation of the minimum is bounded by the smaller expectation. At the two endpoints use one of these affine majorants, chosen at the midpoint. The zero tail parameter in the certificate encodes this limit. We always evaluate the geometric series in \eqref{eq:profile} at positive $\lambda$. Explicitly, make every size through a sufficiently large fixed \(T>B\) explicit and use ordinary assignment pairs above it. For these pairs the mass price can be taken arbitrarily small and positive, then their intercept tends to zero as \(T\) tends to infinity. Thus the intended limiting price is approached uniformly.

\paragraph{Covering every histogram.}

Here we select one scan for the whole histogram. The argument uses the first failed inequality as in Schechter \cite[p.~2]{orders}. It also shares the idea of covering size profiles by several budgets with Yao, Wang and Liu \cite{yao}.

Let \(G\) be a lower bound for the logarithm of the desired base. Write each upper bound at an endpoint as \(V_e x\), adding any constant term to every coordinate of \(V_e\) since \(\sum_j x_j=1\). Given rows \(D_i\) already constructed, append a row for one strategy by taking the coordinatewise maximum
\[
       D_j=\max_e\bigg(V_e+\sum_{i<j} a_{ei}(D_i-G\mathbf 1)\bigg),
       \qquad a_{ei}\ge0 .
\]
The maximum runs over all endpoints for that strategy. Empty sums are zero. Rounding entries up or replacing negative entries by zero is safe. Suppose a convex combination of the rows is strictly below \(G\) in every coordinate. Take the first \(j\) for which \(D_j x<G\). Such a row exists, and all earlier \(D_i x-G\) are nonnegative. Hence \(V_e x<G\) at \emph{every} endpoint for the indicated strategy. To choose a strategy with a uniform margin, minimize the largest endpoint value over all strategies. This minimum is continuous on the compact profile simplex and is everywhere strictly below \(G\).

The first certificate described in Section~\ref{sec:replay} specifies
47 strategies, 82 intervals and 80 necessary rows. The largest entry of
the final convex combination occurs at the tail and satisfies
\[
                  640868904<640906068\le10^9\log(1.8982).
\]
Hence one complete strategy works with a strict margin for each profile. The ABP uses affine edges by expanding the bounded products and leaves integer scalar linear combinations at the ends. The conversion in Section~\ref{sec:arithmetic} now proves the
permanent assertion of Theorem~\ref{thm:circuits}.

\subsection{Summing the projection costs}\label{sec:projectionprice}

For the second row algorithm all bands contribute to a single cost. This allows us to sort the lists in \eqref{eq:prices} once for each strategy.

Use \(B=128\) and the ordered projection price
\[
 F=\int_0^1\log(1+y(p)^2)\,dp,\qquad
 B_s=s\int_0^1\big(1-(1-p)^{s-1}\big)\log(1/y(p))\,dp\quad(s\ge1)
\]
with \(B_0=0\) and \(0<y(p)\le1\). Use the sorted merge for \eqref{eq:profile} since these charges already sum the entire operation.

The second certificate described in Section~\ref{sec:replay} uses
57 strategies and 560 intervals. The rounded whole-block prices are
checked to be nondecreasing before merging. Over all 129 size cases
the maximum of the convex mixture occurs at size three. In units
of $10^{-30}$ the comparison is
\[
 \begin{aligned}
 659789805309409949366996422839
   &<659789963465930500000000000000\\
   &\le10^{30}\log(1.934386).
 \end{aligned}
\]
These charges are nondecreasing in the size. Since the profile coordinates are nonnegative and sum to one, the minimum cost on each profile is bounded by this same mixture. All strict margins absorb the subexponential overheads by fixing sufficiently small slack in the row algorithms. This proves the permanent assertion of Theorem~\ref{thm:space}.
The same margin will pay for the formula conversions below.

\section{Shallow formulas for the permanent}\label{sec:formulas}

In the polynomial-space algorithm we evaluated
\eqref{eq:deform} over a truncated ring. For a shallow formula we need
to preserve the bounded degrees of the factors in
Section~\ref{sec:rowproject}. A long geometric series at a single row can increase the degree of a factor with \(n\). We first bound how often the long part is needed, then extract the resulting coefficients with scalar evaluations. Throughout this section \(H\) is entropy with natural logarithms. We use \(B=128\) and the strict margin of Section~\ref{sec:projectionprice}. At any scalar specialization of the outer markers there are at most \(n\) residual factors, each of degree at most \(2B\) jointly in visits and matrix entries. Each original anchor has the same degree bound. The number of bands is fixed.

\subsection{Short geometric series}

We separate a short substitution at every row from a correction that can matter at only a small fraction of the rows.

Fix a band \(C_0\) of \(u\) rows. At a fixed Boolean evaluation point \((\epsilon_i)\), the complementary weighting step applies a linear combination of coefficient maps in \(z,w\) to
\begin{equation}
      \prod_{i\in C_0}(1+w b_i)\,
      F\!\left(t_i=z\epsilon_i P_u(w b_i)\text{ for }i\in C_0\right),
      \qquad
      P_\ell(x)=\sum_{j=0}^{\ell}(-x)^j,\quad b_i=a_i-1 .
\label{eq:geometric}
\end{equation}
The remaining visit variables are left untouched. Only coefficients \([w^s z^d]\) with \(s,d\le u\) are used. The \(a_i\) involve only later visits, so all substitutions commute within the class. In the truncated series ring \(P_u(w b_i)\) is the inverse of \(1+w b_i\). The Boolean evaluation count is still \eqref{eq:eval}.

Suppose \(F\) is a product of at most \(c n\) factors of total degree at most \(E\) each in the inputs and remaining visits. Fix a constant integer \(h\ge2\). At every row write the substitution in \eqref{eq:geometric} as the sum of the substitution using \(P_{h-1}\), and the difference of the original substitution and this short one. The sum is taken in the space of linear maps on the full polynomial,
so it also treats repeated powers of a visit correctly. If \(u<h\), using \(P_{h-1}\) alone is exact through the desired order. Otherwise each difference maps into the ideal \((w^h)\), by the factorization of \(x^r-y^r\). Thus only subsets \(J\subseteq C_0\) of difference rows with \(m=|J|\le u/h\) need be considered.

For a fixed \(J\), replace \(b_i\) by an independent scalar variable \(v_i\) wherever it occurs in this step for \(i\in J\), including the multiplier in \eqref{eq:geometric}. Leave all of \(F\) unchanged before the substitutions. Expand the \(m\) differences as \(2^m\) signed terms. After extracting \([w^s z^d]\), the resulting polynomial in \(v=(v_i)_{i\in J}\) has total degree at most \(s\le u\), since every occurrence has a matching power of \(w\). This degree bound holds for every signed term. The original expression is restored by evaluating its monomials at \(v_i=b_i\).

Interpolate that polynomial on a total-degree simplex of
\[
                  M=\binom{u+m}{m}
\]
points. Concretely, take \(u+1\) scalar nodes with pairwise unit differences. A vector \(\gamma\) of \(m\) nonnegative indices with \(|\gamma|\le u\) specifies one point. The products of the coordinate Newton polynomials indexed by the same set of indices form a basis, triangular in total order by degree, with unit diagonal evaluations. Thus the coefficient of each \(v^\alpha\), \(|\alpha|\le u\), is a linear combination of these \(M\) values. For a given \(\alpha\) append \(\alpha_i\) copies of the original factor \(b_i\) for each \(i\in J\). This uses at most \(u\) additional bounded-degree factors. The direct bound of \(M^2\) terms allows both the coefficient and evaluation indices. Interpolating on this simplex is valid after the required \(w\)-coefficient has been taken. Equivalently, take a weighted sum over the simplex and \(w,z\) points with the same coefficients, since the maps are linear.

At a fixed \(v\) point, interpolate \(w,z\) over polynomially many scalar values. Indeed the original product has total degree at most \(cnE\). Each substituted variable costs at most \(u+h\) in \(w\) and one in \(z\), with at most \(u\) additional powers of \(w\) from the multipliers. Thus polynomially many points suffice even before coefficient cancellations. The long \(P_u(wv_i)\) are now scalar expressions. The substitutions on the other rows use \(P_{h-1}(wb_i)\), of bounded degree in the remaining variables. Consequently each old factor has new degree at most \(E\max(1,(h-1)2B)\). There are at most \(u\) new multiplier factors and \(u\) appended factors. Their degrees are at most \(2B\).

The number of terms due to these operations is at most a polynomial times
\[
       \sum_{m\le u/h}\binom um 2^m\binom{u+m}{m}^2
          \le (u+1)\exp(u L(h)),\qquad
       L(h)=H(1/h)+\frac{\log 2}{h}
                     +2(1+1/h)H(1/(h+1)).
\]
This follows from the usual binomial entropy bound and monotonicity on the indicated range. In particular \(L(h)\to0\). Apply the procedure to the fixed sequence of bands in order. Their sizes sum to \(n\). Starting with at most \(n\) residual factors, each term ends with at most \(3n\) factors of degree at most a constant \(E_*\) depending on \(B,h\) and the number of bands. The expansion cost at all classes together is \(\exp(n L(h)+o(n))\). The argument is valid separately for each summand obtained at a preceding class, by linearity in \(F\).

\subsection{Coefficients over the integers}

We now group the factors into \(t\le\lceil 3n/g\rceil\) chunks of at most \(g\) factors each. Their degrees are at most \(D=gE_*\) for a fixed integer \(g\). Take degree \(n\) at the output by distributing homogeneous degrees among the chunks. There are at most \((D+1)^t\) choices, and each homogeneous component expands into polynomially many monomials. Interpolation used above may introduce extension coefficients. We explain how to remove them while keeping this product structure.
For a polynomial \(P(Y)\) of total degree at most \(t\) in \(r\) variables write \(D_aP(v)=[Z^a]P(v+Z)\). Over the integers, each coefficient of \(P\) is a fixed integer linear combination of the data
\begin{equation}
             D_aP(v),\qquad v\in\{0,1\}^r,\quad |a|\le\lfloor t/2\rfloor.
\label{eq:boolean}
\end{equation}

Put \(H_i=Y_i^2-Y_i\). Write \(P=\sum_a H^a Q_a(Y)\), with all \(Q_a\) multilinear and \(|a|\le\lfloor t/2\rfloor\). Indeed \(H^a Y^b\) for \(b_i\in\{0,1\}\) has leading monomial \(Y^{2a+b}\) with coefficient one, and its other terms have smaller total degree. This gives an integral triangular basis, using only \(2|a|+|b|\le t\). Recover the \(Q_a\) in increasing order of \(|a|\). After subtracting the terms of lower order in \(H\), the coefficient \(D_a\) at \(v\) is
\[
                \prod_i(2v_i-1)^{a_i}Q_a(v),
\]
since \(H_i(v_i+Z_i)=(2v_i-1)Z_i+Z_i^2\). The multiplier is a sign. Ordinary multilinear interpolation on the Boolean cube, using inclusion--exclusion, gives all coefficients of \(Q_a\). This proves \eqref{eq:boolean} without denominators and works after any base change.

If \(P\) is homogeneous of degree \(t>0\), the data of order \(j\) in \eqref{eq:boolean} are coefficients of the homogeneous degree-\(j\) polynomial
\[
                     [\lambda^{t-j}]P(\lambda v+Z).
\]
Apply \eqref{eq:boolean} recursively to this polynomial. The remaining degree at least halves each time. It follows that every coefficient map on degree \(t\) is an integer linear combination of maps
\begin{equation}
      P\ \longmapsto\
       [\lambda_1^{\beta_1}\cdots\lambda_k^{\beta_k}]
                 P\!\left(\sum_{i=1}^{k}\lambda_i v_i\right),
      \qquad v_i\in\{0,1\}^r,
\label{eq:halving}
\end{equation}
with \(t_0=t,\ t_i=t_{i-1}-\beta_i\le\lfloor t_{i-1}/2\rfloor,\ t_k=0\). Stop immediately on reaching zero. Then \(k\le1+\lfloor\log_2 t\rfloor\). Combining repeated maps, their number is at most \((2^r(t+1)+1)^{1+\lfloor\log_2 t\rfloor}\). For \(r=O(\log n),t=O(n)\) this is \(\exp(O((\log(n+1))^2))\). The case \(t=0\) is immediate.

\subsection{A product of extension-valued factors}

We apply the Boolean coefficient maps to a product over a free algebra. This pays for the length of the product while allowing the rank of the algebra to grow logarithmically.

Let \(S\) be free of rank \(r\) as a module over a commutative ring \(R\), with a commutative \(R\)-algebra structure and basis \(e_1,\ldots,e_r\). Write the factors as \(G_j=\sum_\ell g_{j\ell}(X)e_\ell\) and define
\[
             P(Y)=\prod_{j=1}^t\Big(\sum_{\ell=1}^r g_{j\ell}(X)Y_\ell\Big).
\]
Any \(R\)-linear coordinate of \(\prod_jG_j=P(e_1,\ldots,e_r)\) is a linear combination of coefficients of the homogeneous degree-\(t\) polynomial \(P\). For \eqref{eq:halving} expand only the \(\lambda\)'s. Every assignment of the \(t\) factors to the \(k\) directions with counts \(\beta_i\) gives one product of \(t\) base-ring factors of the form \(\sum_\ell g_{j\ell}(X)(v_i)_\ell\). Their count is
\[
             \frac{t!}{\prod_i\beta_i!}
                 =\prod_i\binom{t_{i-1}}{\beta_i}
                 \le 2^{\sum_i t_{i-1}}\le4^t .
\]
This counts assignments without dividing in \(R\). Each new factor retains the old degree bound, including homogeneity if present. An outside scalar in \(S\) may be included in the output coordinate map. For \(r=O(\log n)\) and \(t=O(n)\) this proves the required product expansion by \(4^t\exp(o(n))\) terms.

\subsection{Two coprime denominators}

Two interpolation grids will give integer multiples of the permanent with coprime multipliers. Combining their top sums will remove those multipliers without increasing depth.

Fix \(M=(n+1)^C\), enlarged to an integer dominating every required number of points in the projection construction. One branch works over \(\mathbb Z[1/M!]\), taking the points \(0,1,\ldots,M-1\). For the other, put \(r=\lceil\log_2 M\rceil\) with \(M\ge2\). For every prime \(p\le M\) choose a monic degree-\(r\) irreducible polynomial over \(\mathbb F_p\). By the Chinese remainder theorem lift these coefficient lists simultaneously to one monic \(f\in\mathbb Z[T]\). The quotient \(S_0=\mathbb Z[T]/(f)\) is free of rank \(r\).

Choose \(M\) distinct binary coefficient lists in the power basis of \(S_0\). Their pairwise differences are nonzero modulo every \(p\le M\) in the field \(S_0/pS_0\). For each such difference, its multiplication matrix therefore has determinant nonzero modulo all these primes. Let \(D_0\) be the product of the absolute determinants over the pairs. It is positive and coprime to \(M!\). Over \(R=\mathbb Z[1/D_0]\) all these differences are units in \(S=R[T]/(f)\) by the adjugate formula. This supplies all required nodes in the second branch.

The construction above uses only unit differences on the homogeneous depth-four branch. In the second family apply the preceding product expansion to its chunk products, projecting onto the coefficient of \(1\) in the power basis of \(S\). The output permanent has coefficients in the base ring, so this projection preserves it. Clear denominators in the two finite formulas to obtain integral formulas for \((M!)^a\operatorname{per}\) and \(D_0^b\operatorname{per}\) for some nonnegative integers \(a,b\). One may clear denominators factor by factor in each top product and place any remaining multiple on that product. Bézout's identity for these two coprime scalars combines the top sums into the desired integral formula.

This gives a sum of products of homogeneous sums of monomials with bounded degree. The extra exponent for this step is at most \(3\log(4(D+1))/g+o(1)\).

\subsection{Affine factors over the rationals}

Following the depth reduction of Gupta, Kamath, Kayal and Saptharishi
\cite{perm-gkks}, we allow high intermediate degree in the depth-three
formula. The following rational-function argument keeps the coefficients
rational. Use ordinary rational interpolation throughout. Homogenize each chunk to degree \(D\) with one extra variable and set it to one at the end. For linear forms \(L_1,\ldots,L_D\) write
\[
 R(z)=\prod_{S\subseteq[D]}\left(1-z\sum_{j\in S}L_j\right)^{(-1)^{D-|S|}}
 =1-(D-1)!\,z^D\prod_j L_j+O(z^{D+1}).
\]
Indeed, the formal logarithm in degree \(k\) is \(-1/k\) times an alternating sum of \(k\)th powers. Only terms using every index survive. For a monomial of a chunk \(G_i\), absorb its coefficient divided by \(-(D-1)!\) into its first linear form. Multiply the corresponding functions over its monomials to obtain \(R_i=1+z^DG_i+O(z^{D+1})\). Thus
\[
 \prod_iG_i=[z^{tD}]\prod_i(R_i-1).
\]
Expand into \(2^t\) fractions \(P/Q\) with \(P,Q\) products of polynomially many linear factors in \(z\) with constant term one. Replace \(1/Q\) through the required order by \(\sum_{j=0}^{tD}(1-Q)^j\). Expand by the binomial theorem and interpolate each polynomial \(PQ^j\) in \(z\). Its degree is polynomial and at each scalar point it is a product of affine forms after dehomogenization. This adds at most \(3\log(2)/g+o(1)\) to the exponent.

First fix the bands and tolerances, then choose \(h\) large enough for the geometric series error in the exponent, and finally choose \(g\) large enough for both conversions. All these losses can fit within the strict margin. The integer linear combinations in Section~\ref{sec:moments} use only the outer sum. This proves Theorem~\ref{thm:depth}. The affine factors in the last construction allow cancellation between inhomogeneous products.

\section{A branching program for the hafnian}\label{sec:elimination}

In a bipartite graph the rows provide a fixed set of labels. On
a general graph we create labels by pairing the vertices ourselves.
An alternating walk through a reference pair is the analogue of a
visit to a row. The first step eliminates some of the pairs. The
second step shares the computation across the resulting smaller
matrices, giving the hafnian part of Theorem~\ref{thm:circuits}.

\subsection{Eliminating outside pairs}\label{sec:outside}

We use an alternating-walk reduction to smaller hafnians, as in Li \cite[Corollary~16]{perm-li}. The following rooting convention keeps the identity integral and fixes the multiplicity of each cycle.

Pair consecutive vertices in the input order. Write \(O\) for the vertices in \(w\) outside pairs and \(T\)
for those in the \(k=n-w\) remaining pairs, called terminals. Superimpose the reference edges of only the outside pairs on a perfect matching. There are closed alternating cycles on outside pairs and alternating paths joining two distinct terminal vertices. A path may be one matching edge. A cycle on one pair means the matching uses its reference edge.

Give each outside pair a variable \(x_i\) and put \(K(x)=\bigoplus_i x_i J\) with \(J\) the swap matrix on two slots. Write \(H=A_{OO}\) and \(L=A_{TO}\). As a series truncated in total outside degree at \(w\), use
\[
 W(x)=(I-K(x)H)^{-1}K(x),\qquad C(x)=A_{TT}+LW(x)L^\top .
\]
Each inverse is the finite sum of geometric powers. A nondiagonal entry \(C_{uv}\) counts walks from \(u\) to \(v\) alternating between matching edges and outside reference edges. The matrix is symmetric by reversing a walk. Within the hafnian, take the smaller terminal endpoint as the start of each path.

Let \(u_i,v_i\) be the two slots of outside pair \(i\), in input order. Define \(c_i(x)\) to be the same path expression between \(u_i,v_i\) using only outside pairs with index greater than \(i\). Put
\[
                    D(x)=\prod_{i=1}^{w}(1+x_i c_i(x)).
\]
The nonconstant term closes this path with the reference edge of pair \(i\). On a squarefree term each cycle has its unique least pair and the specified starting slot fixes its orientation. Repetitions in a walk or between components have an exponent above one and cannot survive the desired coefficient. It follows directly that
\begin{equation}
 \operatorname{haf}A=[x_1\cdots x_w]D(x)\operatorname{haf}C(x)
     =[t^w]\sum_{\tau\in\{0,1\}^w}(-1)^{w-|\tau|}
                 D(t\tau)\operatorname{haf}C(t\tau).
\label{eq:alternating}
\end{equation}
Indeed the Boolean sum enforces positive support on all outside pairs and degree \(w\) then forces exponent one at each. We need equality only at the squarefree coefficient. The values of the exterior series at repeated visits can differ.

For example, take just the outside pair \(\{1,2\}\) and terminals \(3,4\). Then \(D=1+x_1 A_{12}\), and
\[
  C_{34}=A_{34}+x_1(A_{31}A_{24}+A_{32}A_{14})\pmod{x_1^2}.
\]
Thus the coefficient of \(x_1\) accounts once for each of the three matchings. The term from \(D\) is the one in which the outside pair closes a cycle by itself.

Calculations at one mask are in \(R[t]/(t^{w+1})\) for the input ring \(R\). Each entry of \(C\), and the whole scalar \(D\), have polynomial-size affine ABPs over \(R\) with the degree in \(t\) tracked by an extra index. Individual walk terms are products along a walk of bounded length and the rooted factors are concatenated. There is no inversion of input weights.

\subsection{Sharing the directions at one center}

We partition masks by a product of Hamming codes \cite{hamming}. Compare the grouping of walk matrices in Fan and Kang \cite{cycles,matchings}. We need an explicit factorization over a truncated polynomial ring, with columns drawn from a single matrix at the center.

Fix \(h=89\), \(q=14\), \(\ell=2^h-1\), \(b=\lfloor n/(\ell+q)\rfloor\), \(k=qb\), \(w=n-k\). For the \(b=0\) case use \eqref{eq:alternating} with no terminal vertices. Its overhead relative to the claimed time is an absolute constant for this finite range.

Divide \(b\ell\) outside pairs into \(b\) groups of length \(\ell\). In each use the binary Hamming code with the nonzero \(h\)-bit words as parity-check columns. A mask has a unique center \(\sigma\) formed by flipping the indicated bit of each nonzero syndrome. Extra outside pairs stay fixed. There are \(2^{w-hb}\) centers. A query in one cell is a word of \(b\) choices, each with \(2^h\) possibilities including no flip. All masks occur exactly once.

At a center let \(K=K(t\sigma)\), \(P=(I-KH)^{-1}\) and \(C=C(t\sigma)\). Form the one direction matrix \(V=LP\). For a query let \(U\) select the two slots of the changed pair in each group, padding by two zero columns at a null choice. For that group let \(\Delta\) have a block \(tJ\) for a change to one, \(-tJ\) for a change to zero and zero for no change. Then \(K(t\tau)=K+U\Delta U^\top\). With
\[
 B=U^\top HP U,\qquad
 Q=\Delta(I-B\Delta)^{-1},\qquad V_\tau=VU,
\]
the exact update is
\begin{equation}
                         C(t\tau)=C+V_\tau Q V_\tau^\top .
\label{eq:update}
\end{equation}
To verify this, expand the new walks by the number of occurrences of \(U\Delta U^\top\). The leading and trailing substrings give \(P\) and \(P^\top\). Each internal substring gives \(HP\), symmetric since \(HP=(I-HK)^{-1}H\). This proves \eqref{eq:update}, including symmetry of \(Q\). The expressions for \(B,Q\) have polynomial-size entry ABPs by the same path construction. The width \(2b\) comes from the mask changes alone. In particular \eqref{eq:update} holds inside the truncated ring, with the full diagonal retained. We never evaluate a truncated polynomial at a nonzero scalar to infer a rank bound over a field.

\subsection{Expanding a query in the directions at its center}\label{sec:directions}

We expand the hafnian of \eqref{eq:update} according to the endpoints that use its second summand. We can then pair their types. This is the hafnian addition formula in Li \cite[Lemma~18]{perm-li} combined with the low-rank expansion of Bj\"orklund, Gupt and Quesada \cite[Appendix~C]{perm-bgq}. We retain the full symmetric pairing matrix so that no factorization over a field is needed.

For a terminal subset \(S\subseteq T\) write \(X_S=\prod_{i\in S}X_i\). Use the multiaffine matching polynomial
\[
       F(X)=\sum_{S\subseteq T}\operatorname{haf}(C[T\setminus S])X_S
\]
with odd hafnians set to zero and the empty hafnian equal to one. Compute all coefficients in \(O^*(2^{2k})\) operations using the recurrence matching the least vertex in a nonempty even set. Each step is linear in smaller table entries, with weights taken from \(C\).

For a symmetric \(2b\)-square matrix \(Q\), let \(\Phi_Q\) pair a list of named variables in all possible ways with pair weight \(Q_{ij}\) on types \(i,j\). Thus \(\Phi_Q(1)=1\) and on a monomial of exponent vector \(\alpha\), choosing any \(i\) with \(\alpha_i>0\) gives
\[
 M_\alpha=\Phi_Q(z^\alpha)
     =\sum_{j:\alpha_j>\mathbf{1}_{i=j}}
       (\alpha_j-\mathbf{1}_{i=j})Q_{ij}M_{\alpha-e_i-e_j}.
\]
This recurrence includes repeated types. It uses no numerical Gaussian distribution. Choosing \(S\) to consist of all endpoints using edges from the second summand of \eqref{eq:update} proves
\begin{equation}
                     \operatorname{haf}C(t\tau)=\Phi_Q(F(V_\tau z)).
\label{eq:pairing}
\end{equation}
All \(M_\alpha\) through total degree \(2k\) can be computed per query in \(O^*(\binom{2k+2b}{2b})\) operations. It remains to produce the polynomial in \eqref{eq:pairing} for all queries. Running a full translation separately for each query would be too costly.

\subsection{A shared table of Hasse derivatives}\label{sec:hasse}

Two queries with the same initial choices use the same columns up to that point. We store the coefficients of their common partial translation only once.

For a group choice \(c\), let \(V_c\) be the corresponding two columns of \(V\) or a zero block. Process the groups in a cyclic order. After \(j\) groups store the coefficients
\begin{equation}
  [X_S z_1^{\alpha_1}\cdots z_j^{\alpha_j}]\,
         F\left(X+\sum_{\nu=1}^j V_{c_\nu} z_\nu\right),
\label{eq:translation}
\end{equation}
where each \(z_\nu\) has two coordinates and \(\alpha_\nu\) is a pair of nonnegative integers. The state retains only the prefix of choices, the prefix of orders and the remaining set \(S\). Enforce
\begin{equation}
      |S|+\sum_{\nu\le j}|\alpha_\nu|\le 2k,\qquad
      |S|\le 2q(b-j).
\label{eq:prune}
\end{equation}
The order notation \(|\alpha_\nu|\) is the sum of its two entries. In \eqref{eq:translation} after pruning, coefficients are understood to contain only paths surviving previous tests. At the final layer the retained outputs will have their full value in the order that owns them.

For the next group copy the table for each of its \(2^h\) choices. Apply the linear substitution on one terminal variable at a time. A term with \(X_i\) may keep it or erase it and multiply by either entry of row \(i\) of the new two-column block with its new variable. Accumulate the two new orders. A single substitution costs polynomial work per retained index and choice. During the substitution keep the old size cap on \(S\), the old bound on total degree and two counters of range at most \(2k\). This suffices since the set only shrinks. Impose the next size cap after all slots have had a chance to change. In particular there is no enumeration of nested pairs of subsets.

\subsection{Choosing a cyclic order}\label{sec:cyclic}

The size cut in \eqref{eq:prune} could discard terms needed later. For each final monomial we choose one rotation in which every term contributing to it survives.

For a final monomial let \(a_i=|\alpha_i|\) in original group order and \(D_*=\sum_i a_i\le 2k\). Among the partial sums of \(b a_i-D_*\) of lengths \(0,\ldots,b-1\) choose the earliest minimum. Rotate to start just after this minimum. The full sum is zero, so every prefix in this rotation has total order at least \(jD_*/b\). At step \(j\) every term contributing to this final coefficient has
\[
                  |S|=D_*-\sum_{\nu\le j}a_\nu\le2q(b-j).
\]
It must come from an original monomial of degree exactly \(D_*\) and leave precisely these slots to be used by later groups. All its contributions therefore survive \eqref{eq:prune}. Run all \(b\) rotations, returning each full monomial from only this prescribed rotation. This works also for zero orders, unequal loads, or ties. For example, for orders \((0,4,2)\) the increments are \((-6,6,0)\), and starting after the minimum gives \((4,2,0)\). No balance condition on the graph is needed.

\subsection{Counting the states}\label{sec:states}

There are more possible prefixes as the computation proceeds, but fewer terminal slots remain. We use both restrictions in the same bound.

For \(s=|S|\), the number of prefix orders is at most \(\binom{2k-s+2j}{2j}\). Its bound from \((1-x)^{-2j}\) at \(x=q/(q+1)\) is \((1+1/q)^{2k-s}(q+1)^{2j}\). Therefore a layer has at most
\begin{equation}
 \sum_{s\le2q(b-j)}\binom{2k}{s}
       (1+1/q)^{2k-s}\big(2^h(q+1)^2\big)^j
 \ \le\ \big(1+2^{h/(2q)}Y\big)^{2k},\qquad
 Y=(1+1/q)(q+1)^{1/q}.
\label{eq:states}
\end{equation}
For the inequality use \(j\le(2k-s)/(2q)\) in each summand, then the binomial theorem. This bound includes the initial subset table and, at \(j=b\), all the moment tables of \eqref{eq:pairing} for the \(2^{hb}\) queries. The cost of the exterior factors in \eqref{eq:alternating} also fits. A single transition may incur the extra factor \(2^h\), an absolute constant. The sets, orders and feasible words can be generated directly. In particular for time accounting one need not enumerate all \(2^{2k}\) sets at a late layer.

Multiplying \eqref{eq:states} by the number of centers leaves the bound
\[
          2^{n-k}\left(2^{-h/(2q)}+Y\right)^{2k}\operatorname{poly}(n).
\]
With \(h=89,q=14\), put \(u=11045/100000\), \(v=130008/100000\). Direct integer powering gives
\[
  2^{89}u^{28}>1,\qquad v^{14}14^{14}>15^{15},\qquad
                    (u+v)^{280}<2^{139}.
\]
Thus the cost is below \(2^{n-b/10}\operatorname{poly}(n)\). Since \(10(2^{89}-1+14)<2^{93}\), the floor in \(b\) changes only the constant. This bounds the total number of states up to polynomial factors.

\subsection{Contracting the tables in a branching program}

For each query build the moment recurrence as one ABP with multiple
outputs. Reverse its edges and join its outputs to the corresponding
outputs of the forward translation. By commutativity this contracts
\eqref{eq:pairing} without copying a prefix table for every query.
Attach the exterior factor to the query exit. Track the degree of \(t\) on the whole program and take the coefficient at \(w\). Replacing entry weights by their polynomial-size walk ABPs and using parallel branches for scalar sums gives affine edges with integer constants. This construction uses the full set of possible indices independent of input values.

This proves the hafnian part of Theorem~\ref{thm:circuits}. For
exact evaluation we use Section~\ref{sec:arithmetic}.

\section{The hafnian in polynomial space}\label{sec:streaming}

To evaluate \eqref{eq:pairing} without storing the table of
Section~\ref{sec:hasse}, split the directions into a prefix and a suffix.
Once we fix the vertices used by the suffix, we can reuse one prefix
value for many completions. That value is a matching sum. The more
vertices it leaves uncovered, the more we save by \eqref{eq:entropy}.

\subsection{A weighted sum with uncovered vertices}\label{sec:paths}

We first prove the scalar bound that makes the split useful. The
labels for this step are the $N$ pairs of a reference matching in
the smaller problem.

\begin{lemma}\label{lem:partial}
On $2N$ vertices let $C_{uv}$ be edge weights and $\lambda_v$ vertex
weights in a commutative ring with identity. Put $\eta=1/1000$.
Uniformly for $0\le e\le N$, the sum
\[
    \sum_{\substack{M\text{ matching}\\ |M|=N-e}}
       \prod_{uv\in M} C_{uv}\prod_{v\notin V(M)}\lambda_v
\]
can be computed in polynomial space with at most
\begin{equation}\label{eq:partial}
       2^{\,N H_2(\min\{1/2,(1-e/N+\eta)/2\})+o(N)}
\end{equation}
ring operations for $N\ge1$.
\end{lemma}

\begin{proof}
Superimpose a fixed pairing on the vertices. Every component is a
closed alternating cycle or an alternating path with two uncovered
ends. There are exactly $e$ paths, including a reference pair by
itself if both its slots are uncovered. Call the reference pairs
labels and measure lengths in labels. For $B=2000$, at most
$N/(B+1)$ paths are longer than $B$.

\paragraph{Finding many anchors.}
Apply Lemma~\ref{lem:orders} just to the disjoint sets of labels of
paths of length at most $B$, taking $K\ge 2B/\eta$. Under independent
colors, the expected number of short paths with a tie in the earliest
color is at most
\[
    \frac1K\sum_{\text{short paths }P}\binom{|P|}{2}
                      \le \frac{NB}{2K}\le \frac{\eta N}{4}.
\]
The tie count is a sum of pattern counts, so fix the lemma's tolerance
small enough that their total error is at most $\eta N/4$. The loss
from long paths is less than $\eta N/2$. Consequently some coloring
has at least $e-\eta N$ anchored paths. Use the first coloring that
reaches this threshold, recording just the number of anchored paths
in it and each earlier coloring as in Section~\ref{sec:orders}.
This is the same selection rule as for row partitions, with a different
test of success.

\paragraph{Building the residual product.}
For each short simple path, multiply the edge weights and both endpoint
weights by the appropriate counting markers and one marker for an open
path. Include every visit except at the anchor if it has one. Sum the
anchored terms into $a_i$ at their respective anchors. These sums
depend only on later visits as required by \eqref{eq:project}.
Enumerate the paths in polynomial time, orienting each once by its two
distinct endpoint slots. The remaining short paths go in the residual
product, along with every cycle and every long path.

Use the least numerical label of a component as its root. For cycles
use the rooted walks from Section~\ref{sec:outside}. For a long path
start two arms at the two distinct slots of its root. Each arm takes
zero or more steps, each consisting of a matching edge to a slot of a
label strictly larger than the root, followed by that label's reference
edge. End at any current slot and multiply by its vertex weight.
Include the root visit once, a visit at each step, and an open-path
marker once for the two arms. Sum over lengths with total component
size between $B+1$ and $N$. The root slots distinguish the arms, so
each simple path occurs once. Walk sums by length and slot take
polynomial time at a scalar assignment. Repeated visits and
intersections vanish under projection.

\paragraph{Applying the projection.}
Keep exactly $e$ paths and the first-coloring conditions. Only degree
lists with at least $a=\max\{0,e-\eta N\}$ anchors are needed.
Substitution in \eqref{eq:entropy} gives \eqref{eq:partial}, including
the case $a=0$. Each of the $O(\log(N+2))$ count markers has degree
at most $N$ after projection. Section~\ref{sec:grid} therefore gives
the stated space bound with a uniform $2^{o(N)}$ overhead.
For the finitely many smaller orders outside Lemma~\ref{lem:orders},
direct enumeration suffices.
\end{proof}

The empty graph contributes one. For an odd number of vertices we
will add an isolated vertex of activity one, always unmatched.

\subsection{Reusing a prefix across completions}\label{sec:split}

We can now evaluate the prefix by Lemma~\ref{lem:partial}.
Bounding the degree of the suffix limits how many vertex sets
we must consider. Use the notation of Section~\ref{sec:elimination} with new parameters. Let \(M=1000\), \(\ell=2^h-1\), and take
\[
 b=M\left\lfloor\frac{n}{M(\ell+q)}\right\rfloor,\quad
 k=qb,\quad w=n-k .
\]
For \(b=0\) use the outside identity with all pairs outside. Otherwise divide the \(b\) Hamming blocks into \(M\) equal groups. At one of \(2^{w-hb}\) centers let \(C,V\) be the shared matrices. A query chooses two columns per block, padded by zeros at a null choice, to give \(V_\tau\). The query matrix on \(2k\) vertices is \(C+V_\tau Q V_\tau^\top\) over \(R[t]/(t^{w+1})\). The pairing matrix \(Q\) is symmetric of order \(2b\) and can depend on the entire query. All evaluations below commute with this truncated ring.

For a fixed \(d\) between zero and \(k\), put \(\rho=d/k\). In the terminal matching polynomial, take the part
\[
 F_{2d}(z)=\sum_{|U|=2d}\operatorname{haf}(C[T\setminus U])
                        \prod_{i\in U}(V_\tau z)_i .
\]
Applying the pairing map of Section~\ref{sec:directions} gives the contribution \(\Phi_Q F_{2d}\) of \(d\) update edges. Refine by degrees \(D_g\) on the \(M\) groups of variables, of sum \(2d\). There are polynomially many lists \(D\). Denote the multihomogeneous part by \(G_D\).

Rotate the groups by the earliest-minimum rule of Section~\ref{sec:cyclic} applied to \(D\). For a fraction \(p\) with \(pM\) integral, leave the last \(pM\) groups as the suffix. Let \(P\) denote the prefix coordinates and \(J\) the suffix coordinates. The total suffix degree \(a\) satisfies \(a\le 2dp\). Write \(s=a/(2k)\). The value of \(p\) will depend only on \(\rho\) and the version of the algorithm.

At a node \(z\) decompose \(G_D(z)\) by the set \(S\) of the \(a\) vertices using suffix variables. For each such set the factorization is
\begin{equation}
\begin{aligned}
 A_S(z_P)&=[y_P^{D_P}]\sum_{\substack{U\subseteq T\setminus S\\|U|=2d-a}}
       \operatorname{haf}(C[T\setminus(S\cup U)])
       \prod_{i\in U}\sum_{l\in P}(V_\tau)_{il}z_l y_{g(l)},\\
 B_S(z_J)&=[y_J^{D_J}]\prod_{i\in S}\sum_{l\in J}(V_\tau)_{il}z_l y_{g(l)},\\
 G_D(z)&=\sum_{|S|=a}A_S(z_P)B_S(z_J).
\end{aligned}
\label{eq:split}
\end{equation}
There is one \(y_g\) per group, with $g(l)$ the group of coordinate $l$.
Apply Lemma~\ref{lem:partial} to $T\setminus S$ with $k-d$ matched edges
and vertex weights $\lambda_i=\sum_{l\in P}(V_\tau)_{il}z_l y_{g(l)}$.
The parameters are $N=\lceil(2k-a)/2\rceil$ and $e=N-(k-d)$.
The $M$ group markers take only polynomial space since $M$ is fixed.
Taking their prescribed coefficient gives $A_S$. For odd \(a\) the additional isolated vertex always contributes activity one. Compute \(B_S\) by polynomial multiplication in the fixed number of markers. Crucially \(A_S\) is independent of every suffix choice, including the matrices used to calculate \(Q\).

For \eqref{eq:split} the order of the loops is center, \(d\), group degrees, prefix choices, \(S\), prefix node. Compute \(A_S\) once. Holding this one value, stream all suffix choices and suffix nodes with the weights below. Multiply each contribution by the exterior sign and \(D(t\tau)\) of the outer formula and accumulate the coefficient at \(t^w\). The scalar exterior series and the degree profile \(D\) are separate objects. The case \(p=0\) has one empty suffix and \(S=\varnothing\).

\subsection{Streaming the pairing weights}\label{sec:weights}

The remaining task is to weight scalar values at interpolation nodes. We first compress the pairing computation by collecting copies of a common type.

For a multi-index \(\alpha\) write \(|\alpha|_g\) for its degree in group \(g\). Throughout, use node indices \(v\) with \(|v|_g\le D_g\). A basic subroutine is the moment
\[
   M_\alpha=\Phi_Q(z^\alpha).
\]
This is a hafnian of named copies with types \(i\) of multiplicities \(\alpha_i\). Keep \(Q_{ii}\) as the edge value between distinct copies of type \(i\). Make a consecutive run of \(\lfloor\alpha_i/2\rfloor\) reference pairs of identical copies of type \(i\) for each type. Pair all remaining odd copies at the end. Apply the integral outside-pair identity with no terminals, using a fresh variable for its coefficient. Two masks with the same counts in each run and the same bits at the end have the same rooted product. Indeed, deleting the inactive pairs leaves the identical ordered sequence of active slot types, including the later subsequences for each root. Enumerate counts with binomial multipliers. This takes polynomial space and at most a polynomial times
\begin{equation}
        \prod_i w_{\alpha_i},\qquad
        w_j=(1+\lfloor j/2\rfloor)(\sqrt2)^{j\bmod 2}
\label{eq:runs}
\end{equation}
operations. The factor involving \(\sqrt2\) just counts the leftover binary choices in pairs. It is not a ring constant.

\subsection{Interpolation over arbitrary rings}\label{sec:ring}

We recover each coefficient on its own rectangular grid. Restricting to a fixed degree profile lets the computation discard all the other monomials at once.

Use the nodes \(\xi_j\) from Lemma~\ref{lem:grid} through degree \(2k\). For each \(v\) multiply \(G_D(\xi_v)\) by
\begin{equation}
 \sum_{\substack{\alpha\ge v\\|\alpha|_g=D_g\ \forall g}}
 M_\alpha
 \prod_i\left(\prod_{\substack{0\le j\le\alpha_i\\j\ne v_i}}
                 (\xi_{v_i}-\xi_j)\right)^{-1}.
\label{eq:rectangle}
\end{equation}
The sum over \(v\) equals \(\Phi_Q G_D\). For each \(\alpha\), taking the top univariate coefficient on its rectangle kills any monomial with a smaller exponent in at least one coordinate. Equal total degree leaves just \(\alpha\). Iterate the orders above each node with the residual degree in each group prescribed. The total cost for one full query and one \(S\) is bounded up to polynomial factors by
\[
   \sum_{|\alpha|=2d}\prod_i(\alpha_i+1)w_{\alpha_i}.
\]
Every admissible \(v\) has some completion. Depth-first composition loops with these totals avoid any search over invalid full words.

\subsection{Combining the weights at integer nodes}\label{sec:integer}

For integer weights, consecutive nodes let us add all pairing weights at a given node by one application of the preceding subroutine. This reduces the time exponent.

Use the consecutive integer nodes \(0,\ldots,2k\) for \eqref{eq:rectangle} over the rationals. The product of inverse differences becomes \((-1)^{2d-|v|}/(v!(\alpha-v)!)\) with multi-index factorials. For \(r_g=D_g-|v|_g\), the whole multiplier in \eqref{eq:rectangle} is therefore
\begin{equation}
     \frac{(-1)^{\sum_g r_g}}{v!\prod_g r_g!}\,
     \Phi_Q\left(z^v\prod_g\left(\sum_{i\in g}z_i\right)^{r_g}\right).
\label{eq:integer}
\end{equation}
Expand each power by the multinomial theorem to check the equality. Treat each sum as one more type of multiplicity \(r_g\), assigning its pair weights by bilinearity. There are only \(M\) such extra types. By \eqref{eq:runs} they incur polynomial cost. Now one full query and one \(S\) cost at most a polynomial times
\[
                  \sum_{|v|\le 2d}\prod_i w_{v_i}.
\]
This avoids a second exponential loop over orders.

For integers multiply the entire outer sum by \((2k)!\). The denominator in \eqref{eq:integer} divides \((2d)!\) and hence \((2k)!\). Form the scaled multipliers directly as integers. With \(U\) a power of two greater than twice the hafnian magnitude bound in Section~\ref{sec:arithmetic}, do all ring operations modulo \((2k)!\,U\). Take the representative of the final result, divide it exactly by \((2k)!\) and read the signed residue modulo \(U\). This uses polynomial-bit arithmetic despite the factorials. Clear denominators before this procedure for rational weights. For both bounds the set of counters, each matrix, truncated series and scalar grid computation fit in polynomial space.

\subsection{Balancing prefix and suffix costs}\label{sec:rates}

We bound the cost of the prefix evaluation and the total work on its suffixes separately. Divide total cost by \(2^w\), the number of full queries, and measure its logarithm per terminal pair \(k\). Suppress polynomial factors and the uniform \(o(k)\) overhead in the exponent. The number of prefix choices times centers is \(2^{w-phb}\). The suffix loop takes the count back to \(2^w\). The choices of $d$ and of the $M$ group degrees have polynomial
cost. Since $s=a/(2k)\le p\rho$, the number of sets $S$ at a fixed
split is bounded by \(2^{2kH_2(s)}\).

Write \(L(u,v)=u\log_2(1+v/u)+v\log_2(1+u/v)\), continuously extended at zero. The number of prefix nodes is at most
\[
          \binom{2k(\rho-s)+2(1-p)b}{2(1-p)b}.
\]
Here $N=k(1-s)+O(1)$ and $N-e=k-d$ in Lemma~\ref{lem:partial}.
Taking logarithms of the binomial bound and using \eqref{eq:partial} gives
a logarithmic prefix cost per terminal pair of at most
\begin{equation}
 2H_2(s)+(1-s)H_2\left(\min\left\{\tfrac12,
                      \frac{1-\rho}{2(1-s)}+\frac{\eta}{2}\right\}\right)
   +L(2(\rho-s),2(1-p)/q)-ph/q .
\label{eq:prefix}
\end{equation}
The possible dummy vertex changes the logarithm by \(o(k)\) uniformly by continuity of entropy. Terms from scanning center masks cost at most \(2^w\) times a polynomial and are covered separately.

For the suffix work use a parameter \(0<x<1\) and define
\[
  R_2(x)=\sum_{j\ge0}w_jx^j=\frac{1+\sqrt2 x}{(1-x^2)^2},\qquad
  R_3(x)=(xR_2(x))'=\frac{1+3x^2+2\sqrt2 x(1+x^2)}{(1-x^2)^3}.
\]
The integer case uses \(i=2\) and arbitrary rings use \(i=3\). The full-query sums following \eqref{eq:rectangle} and \eqref{eq:integer} are bounded by \(x^{-2d}R_i(x)^{2b}\), because the total degree used is at most \(2d\) and the terms are nonnegative in this count. Thus the remaining price is at most
\begin{equation}
                2H_2(s)+2\rho\log_2(1/x)+(2/q)\log_2 R_i(x).
\label{eq:suffix}
\end{equation}

For exact counts choose $i=2,q=32,h=272$. For arbitrary rings choose
$i=3,q=45,h=345$. The interval calculation in
Section~\ref{sec:cells} gives a suffix fraction $p$ for each $\rho$
that keeps \emph{both} \eqref{eq:prefix} and \eqref{eq:suffix} below $0.9986$.

After absorbing the uniform \(o(k)\) term for sufficiently large inputs, time is at most \(2^{n-k/1000}\) times polynomial factors. Since \(q2^{h+5}>1000(2^h-1+q)\), taking \(b\) in multiples of \(M\) costs a constant factor and gives the stated exponents. The finitely many smaller orders can be absorbed in that constant. This proves the hafnian assertions of Theorem~\ref{thm:space}.

The two polynomial-space constructions used exactly the same projection.
For the permanent every residual factor also had bounded degree.
Long walks in the hafnian construction have no such bound, so the depth
reduction in Section~\ref{sec:formulas} does not carry over directly.

\section{Verifying the exponential bounds}\label{sec:verification}

The permanent estimates use two finite lists of strategies. The
polynomial-space hafnian estimates use a subdivision of the possible
degrees. We describe the rounding and subdivision here, then give
instructions for checking all the numerical claims.

\subsection{Rounding the permanent certificates}\label{sec:rounding}

The two files listed in Section~\ref{sec:replay} specify candidate parameters and nonnegative weights.
The programs recompute the costs in Sections~\ref{sec:abpprice}
and~\ref{sec:projectionprice} using integer arithmetic.

The scan file gives \(A/C\) in thousandths, \(C,\lambda,g_i\) and the implication and mixture weights in units of \(10^{-8}\), and mesh coordinates in units of \(10^{-4}\). Sum the differentiated binomial probabilities exactly before rounding a tangent up, since individual summands can have either sign. Round endpoint prices and the implied rows up on the \(10^{-9}\) grid. In the second file the positive tail parameter, the values of \(y\), class prices and weights are in units of \(10^{-14}\). Round \((i/560)^2\) to the nearest multiple of \(10^{-7}\) for each integration endpoint. Round each integral of \((1-p)^{s-1}\) down to a multiple of \(10^{-23}\) before subtracting it from the cell width.

For \(x\ge0\), use \(e^{-x}\le(1+x/2^{64})^{-2^{64}}\), rounding the reciprocal and each successive square up in units of \(10^{-48}\). For a logarithm, write the argument as \(2^k r\) with \(1\le r\le2\). Put \(z=(r-1)/(r+1)\le1/3\). Use
\[
   \log r=2\sum_{j=0}^{23}\frac{z^{2j+1}}{2j+1}
                   +E,\qquad 0\le E\le\frac{2(1/3)^{49}}{49(1-1/9)}.
\]
In units of \(10^{-16}\), round \(z\), the two multiplications for each next odd power, and each summand down. The error in an odd power is less than six units by induction. Indeed each multiplication contracts the previous error by at least a factor of three and adds at most two units. The tail costs less than one unit. Thus adding \(340\) units to the lower sum suffices. For \(\log 2\) floor the 24 exact summands separately and add 25 units for the upper bound. Choose the appropriate endpoint according to the sign of \(k\). The tests use lower bounds for the target logarithms and upper bounds for costs.

\subsection{Bounding the hafnian costs on closed intervals}\label{sec:cells}

We give the complete choice of parameters and an interval bound for every degree. Divide the range $[0,1]$ of $\rho$ into 500 equal closed cells
$[\ell_0,r]$. Each cell has one value of $p$ for both its costs.
For each list below the first coordinate is an upper endpoint in thousandths and the second is \(1000p\). Start at zero and use the indicated value up to that endpoint. At a shared endpoint either choice works.

\begin{itemize}

\item
  Exact counts use \(i=2,q=32,h=272\). The list is \((588,61),\allowbreak (608,58),\allowbreak (622,56),\allowbreak (630,55),\allowbreak (638,54),\allowbreak (654,52),\allowbreak (670,50),\allowbreak (708,46),\allowbreak (1000,0)\).
\item
  Ring operations use \(i=3,q=45,h=345\). The list is \((536,55),\allowbreak (554,52),\allowbreak (568,50),\allowbreak (582,48),\allowbreak (598,46),\allowbreak (622,43),\allowbreak (1000,0)\).
\end{itemize}

To verify a cell set \(u=pr\), \(c=\min\{1/2,(1-\ell_0)/(2(1-u))+\eta/2\}\). In \eqref{eq:prefix} replace the entropy of the matching term by \(H_2(c)\) and \(\rho\) inside \(L\) by \(r\). Both replacements are upper bounds since \(s\le u\). This new expression is increasing in \(s\) up to \(u\). Indeed, for \(0<s\le pr\) its derivative is
\[
 2\log_2\left(\frac{1-s}{s}\frac{r-s}{r-s+(1-p)/q}\right)-H_2(c)
 \ \ge\ 2\log_2\left(\frac{1-pr}{p(r+1/q)}\right)-1>0
\]
using \(p\le 1/10\) and \(q\ge30\). For \(p=0\) only \(s=0\) occurs. The upper bound on \eqref{eq:prefix} is consequently
\[
      2H_2(u)+(1-u)H_2(c)+(1-p)L(2r,2/q)-ph/q .
\]
In \eqref{eq:suffix} use \(s=u,\rho=r\) and \(x=rq/(rq+i)\). The replay uses \(\sqrt2<141422/100000\) and upper bounds on logarithms by 32 binary squarings. Starting with an upward-rounded mantissa in \([1,2]\), each step squares, rounds up and divides by two with upward rounding if the result reaches two. The integer exponent is doubled at the square and increased by one for the division. Thus the maintained number bounds the corresponding power from above. Bounding the final mantissa by two and dividing the logarithm by \(2^{32}\) proves the returned upper bound.

The upper bounds on \eqref{eq:prefix} and \eqref{eq:suffix} are respectively \(0.998316\) and \(0.998209\) for exact counts, and \(0.998137\) and \(0.998353\) for arbitrary rings.

\subsection{Reproducing the checks}\label{sec:replay}

The \href{https://github.com/counthom/algebraic-complexity/tree/334adefe47efb69ac0c6df7979a517a459d7b515/checks/permanent}{permanent certificates and programs}
and the \href{https://github.com/counthom/algebraic-complexity/tree/334adefe47efb69ac0c6df7979a517a459d7b515/checks/hafnian}{hafnian programs}
are part of the 16 December release \cite{release}. With the files
of that revision in place, use Python 3.11 or later with assertions
enabled. From the repository root run
\begin{quote}
\small\ttfamily
python3 -BES checks/permanent/check\_jet\_abp.py\\
python3 -BES checks/permanent/check\_jet\_shallow.py\\
python3 -BES checks/hafnian/check\_shared\_hafnian.py\\
python3 -BES checks/hafnian/check\_stream\_rates.py\\
python3 -BES checks/hafnian/check\_streamed\_prefix.py
\end{quote}
The first two programs read \texttt{jet-abp.json.gz} and
\texttt{jet-shallow.json.gz} from their own directory. The first
checks the common word, all tangent endpoints and the nonnegative
implications. The second integrates the piecewise constant choices
of $y$ and checks the mixture across all block sizes.

The third program checks the powers following \eqref{eq:states} and compares
small instances with direct enumeration. The fourth verifies
\eqref{eq:prefix} and \eqref{eq:suffix} on the cells above. The last tests
the component identities used for polynomial space. The storage bound
follows from the evaluation order in Sections~\ref{sec:grid}
and~\ref{sec:split}.
\Needspace{7\baselineskip}
\phantomsection
\addcontentsline{toc}{section}{References}
\bibliographystyle{linkedtitles}
\bibliography{references}

@misc{covers,
  author = {David Schechter},
  title = {{Nested covers for the permanent}},
  howpublished = {Research draft, permanent-circuit on GitHub, 16 December},
  year = {2026},
  url = {https://github.com/dschechter27875/permanent-circuit/blob/6dcdb2219498bdb2573e81b5681d726aaed00f35/research/nested-covers/Mask_Covers.pdf}
}

@misc{cycles,
  author = {Chenglin Fan and Mingyu Kang},
  title = {{Counting Directed Hamiltonian Cycles in $2^{n-\Omega(n)}$ Time}},
  year = {2026}, howpublished = {arXiv 2612.22254v1, 14 December},
  url = {https://arxiv.org/abs/2612.22254v1}
}

@misc{hafnian-ryser,
  author = {Andreas Bj{\"o}rklund},
  title = {Counting perfect matchings as fast as {Ryser}},
  year = {2011},
  url = {https://arxiv.org/abs/1107.4466}
}

@article{hamming,
  author = {Richard W. Hamming},
  title = {{Error Detecting and Error Correcting Codes}},
  journal = {Bell System Technical Journal}, volume = {29}, number = {2},
  pages = {147--160}, year = {1950},
  url = {https://doi.org/10.1002/j.1538-7305.1950.tb00463.x}
}

@misc{matchings,
  author = {Chenglin Fan and Mingyu Kang},
  title = {{Counting Hamiltonian Cycles and Perfect Matchings in $2^{n-\Omega(n)}$ Time}},
  year = {2026}, howpublished = {arXiv 2612.22254v2, 21 December},
  url = {https://arxiv.org/abs/2612.22254v2}
}

@misc{orders,
  author = {David Schechter},
  title = {{A smaller certificate and a list of row orders}},
  howpublished = {Research note, permanent-circuit on GitHub, 15 December},
  year = {2026},
  url = {https://github.com/dschechter27875/permanent-circuit/blob/6dcdb2219498bdb2573e81b5681d726aaed00f35/research/hash-orders/Permanent_Hash_Orders.pdf}
}

@misc{perm-bgq,
  author = {Andreas Bj{\"o}rklund and Brajesh Gupt and Nicol{\'a}s Quesada},
  title = {A faster hafnian formula for complex matrices and its benchmarking on a supercomputer},
  year = {2018}, eprint = {1805.12498}, archivePrefix = {arXiv},
  url = {https://arxiv.org/abs/1805.12498}
}

@inproceedings{perm-bw,
  author = {Andreas Bj{\"o}rklund and Ryan Williams},
  title = {Computing permanents and counting {Hamiltonian} cycles by listing dissimilar vectors},
  booktitle = {ICALP}, year = {2019}, pages = {25:1--25:14},
  url = {https://doi.org/10.4230/LIPIcs.ICALP.2019.25}
}

@article{perm-gkks,
  author = {Ankit Gupta and Pritish Kamath and Neeraj Kayal and Ramprasad Saptharishi},
  title = {{Arithmetic Circuits: A Chasm at Depth 3}},
  journal = {SIAM Journal on Computing}, volume = {45}, number = {3},
  pages = {1064--1079}, year = {2016},
  url = {https://doi.org/10.1137/140957123}
}

@inproceedings{perm-li,
  author = {Baitian Li}, title = {Counting perfect matchings and {Hamiltonian} cycles faster},
  booktitle = {ICALP}, year = {2026}, pages = {138:1--138:16},
  url = {https://doi.org/10.4230/LIPIcs.ICALP.2026.138}
}

@article{perm-minc,
  author = {Henryk Minc}, title = {Evaluation of permanents},
  journal = {Proceedings of the Edinburgh Mathematical Society}, year = {1979},
  volume = {22}, number = {1}, pages = {27--32},
  url = {https://doi.org/10.1017/S0013091500027760}
}

@misc{release,
  author = {{Radu Curticapean (contributor)}},
  title = {{Smaller circuits for permanents {and} Smaller circuits for hafnians}},
  howpublished = {Two manuscripts and verification files, GitHub, counthom/algebraic-complexity, commit
    \texttt{334adef}, 16 December},
  year = {2026},
  url = {https://github.com/counthom/algebraic-complexity/commit/334adefe47efb69ac0c6df7979a517a459d7b515}
}

@misc{stars,
  author = {Radu Curticapean},
  title = {{Get permanent results faster by counting stars}},
  year = {2026},
  eprint = {2611.03636},
  archivePrefix = {arXiv},
  url = {https://arxiv.org/abs/2611.03636}
}

@misc{tables,
  author = {David Schechter},
  title = {{A two-table circuit for the permanent}},
  howpublished = {Research draft, permanent-circuit on GitHub, 14 December},
  year = {2026},
  url = {https://github.com/dschechter27875/permanent-circuit/blob/6dcdb2219498bdb2573e81b5681d726aaed00f35/proof/Permanent_Circuit.pdf}
}

@misc{yao,
  author = {Zhihao Yao and Zhiwen Wang and Sichao Liu},
  title = {{An $O^*(1.9845^n)$ Algorithm for the Permanent over Commutative Rings}},
  year = {2026}, howpublished = {arXiv 2612.20782},
  url = {https://arxiv.org/abs/2612.20782}
}
\end{document}